\documentclass[11pt,a4paper]{article}
\usepackage{jheppub}
\usepackage{amsthm,mathrsfs}
\usepackage{hyperref}
\makeatletter
\renewcommand{\@fpheader}{}
\makeatother
\renewcommand{\afterLogoSpace}{}
\hypersetup{
  colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfborder={0 0 0},
  pdfsubject={Generation and enhancement of unitary Yang--Baxter operators},
  pdfkeywords={Yang--Baxter equation, braid groups, partial trace, Turaev enhancement}
}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ii}{\mathrm i}
\newcommand{\Talg}{\mathcal T}
\newcommand{\cG}{\mathscr G}
\newcommand{\cY}{\mathscr Y}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\lk}{lk}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks[2]
\toccontinuoustrue
\renewcommand{\beforetochook}{\vspace{2.2em}\thispagestyle{empty}}
\renewcommand{\afterTocRuleSpace}{\clearpage}
\pdftrailerid{}
\makeatletter
\renewcommand{\beforetochook}{\vspace{1.45em}\pagenumbering{roman}\pagestyle{empty}}
\renewcommand{\l@section}{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\let\WTcontents\tableofcontents
\renewcommand{\tableofcontents}{\begingroup\small\setlength{\parskip}{0pt}\WTcontents\endgroup}
\title{Counterexamples to the Galindo--Rowell conjecture}
\renewcommand{\afterAuthorSpace}{}
\renewcommand{\afterAffiliationSpace}{}
\renewcommand{\afterEmailSpace}{}
\abstract{We disprove the classification conjecture of Galindo and Rowell for unitary Yang--Baxter operators in every local dimension $d\ge3$. The counterexamples can be real with finite braid images. For involutions the threshold is four. We prove that every unitary involutive solution in local dimension at most three is monomial in a common site basis and construct symmetric orthogonal counterexamples over $\Q$ for every prescribed pair of block sizes $a,b\ge2$. At every braid level their representations are unitarily equivalent to those of an ordinary direct sum. For each splitting $d=a+b$ with $a,b\ge2$ we identify a full representation class that is a connected component of the involutive solution space. Within it an open dense subset of full measure consists of counterexamples. In dimension three we give a matrix test for generation whenever there is a nontrivial orthogonal splitting with strict label exchange. The nonmonomial classes form two three-tori. A $3$-adic comparison of three- and seven-strand traces treats independent phases. We also characterize invertible Turaev enhancements and compute the link traces for scalar blocks at arbitrary mixed phase.}
\hypersetup{
  pdftitle={Counterexamples to the Galindo--Rowell conjecture}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketleftBigg}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{bracketrightBigg}{005D}
  \pdfglyphtounicode{floorleftbig}{230A}
  \pdfglyphtounicode{floorleftBig}{230A}
  \pdfglyphtounicode{floorleftbigg}{230A}
  \pdfglyphtounicode{floorleftBigg}{230A}
  \pdfglyphtounicode{floorrightbig}{230B}
  \pdfglyphtounicode{floorrightBig}{230B}
  \pdfglyphtounicode{floorrightbigg}{230B}
  \pdfglyphtounicode{floorrightBigg}{230B}
  \pdfglyphtounicode{ceilingleftbig}{2308}
  \pdfglyphtounicode{ceilingleftBig}{2308}
  \pdfglyphtounicode{ceilingleftbigg}{2308}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingrightbig}{2309}
  \pdfglyphtounicode{ceilingrightBig}{2309}
  \pdfglyphtounicode{ceilingrightbigg}{2309}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{braceleftBig}{007B}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracerightBig}{007D}
  \pdfglyphtounicode{bracerightbigg}{007D}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{angbracketleftbig}{27E8}
  \pdfglyphtounicode{angbracketleftBig}{27E8}
  \pdfglyphtounicode{angbracketleftbigg}{27E8}
  \pdfglyphtounicode{angbracketleftBigg}{27E8}
  \pdfglyphtounicode{angbracketrightbig}{27E9}
  \pdfglyphtounicode{angbracketrightBig}{27E9}
  \pdfglyphtounicode{angbracketrightbigg}{27E9}
  \pdfglyphtounicode{angbracketrightBigg}{27E9}
  \pdfglyphtounicode{slashbig}{002F}
  \pdfglyphtounicode{slashBig}{002F}
  \pdfglyphtounicode{slashbigg}{002F}
  \pdfglyphtounicode{slashBigg}{002F}
  \pdfglyphtounicode{backslashbig}{005C}
  \pdfglyphtounicode{backslashBig}{005C}
  \pdfglyphtounicode{backslashbigg}{005C}
  \pdfglyphtounicode{backslashBigg}{005C}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{radicalbigg}{221A}
  \pdfglyphtounicode{radicalBigg}{221A}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{contintegraltext}{222E}
  \pdfglyphtounicode{contintegraldisplay}{222E}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \pdfglyphtounicode{unionmultitext}{2A04}
  \pdfglyphtounicode{unionmultidisplay}{2A04}
  \pdfglyphtounicode{unionsqtext}{2A06}
  \pdfglyphtounicode{unionsqdisplay}{2A06}
  \pdfglyphtounicode{logicalandtext}{22C0}
  \pdfglyphtounicode{logicalanddisplay}{22C0}
  \pdfglyphtounicode{logicalortext}{22C1}
  \pdfglyphtounicode{logicalordisplay}{22C1}
  \pdfglyphtounicode{coproducttext}{2210}
  \pdfglyphtounicode{coproductdisplay}{2210}
  \pdfglyphtounicode{circledottext}{2A00}
  \pdfglyphtounicode{circledotdisplay}{2A00}
  \pdfglyphtounicode{circleplustext}{2A01}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{circlemultiplytext}{2A02}
  \pdfglyphtounicode{circlemultiplydisplay}{2A02}
\fi

\begin{document}
\maketitle

\section{Introduction}\label{sec:1}

Can every unitary solution of the braid equation be built from
monomial solutions, group-type solutions and twisted group algebras?
This is the question posed by Galindo and Rowell in
conjecture~1.1 of \cite{GR}. We show that the answer is negative in
every local dimension greater than two, even for real orthogonal
matrices with finite braid images. For involutions the first
failure occurs one dimension later. Every unitary involution
satisfying the braid equation in local dimension at most three
is monomial in a common site basis. In every higher dimension
we give symmetric orthogonal counterexamples over $\Q$.

Let $V$ be a complex Hilbert space of dimension $d\ge1$. A unitary
Yang--Baxter operator in the braid convention is an $R\in U(V\otimes V)$
such that
\begin{equation}\label{1.1}
 R_1 R_2 R_1=R_2 R_1 R_2,\qquad
 R_j=I^{\otimes(j-1)}\otimes R\otimes I^{\otimes(n-j-1)}
 \quad(1\le j<n).
\end{equation}
The relation is imposed on three sites. On $n$ sites the assignment
$\sigma_j\mapsto R_j$ defines a representation $\rho_{R,n}$ of the braid
group $B_n$. We use the equivalence of \cite{GR},
\begin{equation}\label{1.2}
 R'\sim R \quad\Longleftrightarrow\quad
 R'=z(S\otimes S)R(S\otimes S)^*,
 \qquad S\in U(V),\quad |z|=1 .
\end{equation}

Write $\cY_d$ for the set of solutions and $\cG_d$ for those
generated by definition~6.1 in the first version of \cite{GR}, recalled
in section~\ref{sec:3}. By $\cG_d/{\sim}$ we mean the set of
local orbits meeting $\cG_d$. Our dimension statement is
\begin{equation}\label{1.3}
 \cG_d/{\sim}\ \subsetneq\ \cY_d/{\sim}
 \qquad\Longleftrightarrow\qquad d\ge3 .
\end{equation}

The case $d=1$ is immediate. For $d=2$ we use the known
two-state classification \cite{Dye,CL}. Corollary~\ref{25}
gives the deduction. If $\mathcal I_d=\{R\in\cY_d:R^2=I\}$, the
corresponding statement for involutions is
\begin{equation}\label{1.4}
 (\cG_d\cap\mathcal I_d)/{\sim}\ \subsetneq\ \mathcal I_d/{\sim}
 \qquad\Longleftrightarrow\qquad d\ge4 .
\end{equation}

Here is the construction behind the involutions. Write $V=A\oplus B$.
Use $I$ on $A^{\otimes2}$, a sign times $I$ on $B^{\otimes2}$,
and an arbitrary unitary $C:A\otimes B\to B\otimes A$ and its
adjoint on the two mixed spaces. The ordinary flip gives a generated
solution. Replacing the flip with $C$ leaves the unitary equivalence
class of every representation $\rho_{R,n}$ unchanged. Yet in the
families specified in \eqref{6.2} almost every $C$ gives a
local class outside the proposed construction. This holds for every
pair of sizes $a,b\ge2$, including pairs with common divisors. For
example the splitting $2+3$ in dimension five gives $25$ real
parameters of such classes at fixed mixed phase.

For rational involutions use \eqref{6.4} with the Cayley
transform \eqref{8.4}. The sizes \eqref{8.3} allow
small denominators. Appendix~\ref{app:A} treats every
prescribed pair of sizes. In dimension four \eqref{8.6}
specifies the whole matrix. A different four-state example over
$\Q(\ii)$ has just twenty nonzero entries.

Gluing braid operators along a direct sum was studied by Majid
and Markl \cite{MM}. Lechner, Pennig and Wood classified the
representations of the symmetric groups arising from involutive
solutions in terms of partial traces \cite{LPW}. Different notions
of equivalence for braid operators are discussed in \cite{MR}.
For a splitting into sectors of dimensions three and four,
Pozsgay used arbitrary unitary mixed maps and their adjoints
with both pure crossings equal to the identity \cite{Poz}.
An involutive permutation with a mixed shear occurs in
\cite{PozShear}.
These constructions motivate a separate question. Can a matrix
obtained by gluing admit \emph{some other presentation} within
the recursive rules? Even exclusion of all three basic sources
would leave this question open. An internal orthogonal sum may
replace the distinguished braid element while retaining the
entire algebra tower of a previous construction.

Our argument follows that tower. The first step is a quantitative
partial trace estimate. Conti and Lechner proved normality and
equality of the partial traces and raised the invertibility
question \cite{CL}. We prove $T^*T\ge I$ for the unnormalized
partial trace $T$ and obtain a simultaneous exchange law for
partial traces of polynomials. In section~\ref{sec:3} we use
this estimate and a three-strand trace calculation to force a
nontrivial one-site decomposition in a putative presentation.
A determinant argument and a finitely generated module over the
cyclotomic integers extend the arithmetic obstruction beyond finite
order. For three eigenvalues we also bound the possible
multiplicities by comparing spectral projections of adjacent
generators. This second obstruction removes any coprimality
restriction in the unequal-size case.

Section~\ref{sec:4} isolates the compatibility equations
for the two mixed maps. In dimension three we fix a Bell crossing
on a plane and the identity on a line. Theorem~\ref{12} determines
the two tori of possible local classes and singles out the generated
points. Corollary~\ref{14} recovers the whole family
from traces without an assumed splitting. In particular it gives counterexamples even if the two
directions of every ordinary mixed flip may carry independent
phases. Sections~\ref{sec:6} and~\ref{sec:7} treat
scalar pure blocks. Theorem~\ref{15} identifies an entire class of operators
with equivalent braid representations as a bundle over a
Grassmannian. In the involutive case it is a connected component
of the involutive solution space. The exceptional set in
theorem~\ref{21} works simultaneously for all double-crossing
phases.
Section~\ref{sec:8} replaces the dimension count by explicit
matrices and proves \eqref{1.3} and \eqref{1.4}.
For the positive part of \eqref{1.4}, the main issue
is an involution with the same partial trace as the three-state
flip. In theorem~\ref{26} the sign projection on
three sites recovers a space of three-by-three matrices. Its
determinant either vanishes identically or recovers a common
system of three orthogonal lines. This gives a direct local
classification in the flip representation class.

Theorem~\ref{4} characterizes the operators that admit
an invertible weight in Turaev's construction \cite{Tur}.
The calculation in section~\ref{sec:9} gives a sum over the
two-colourings of a link. Related linking-number interactions
occur in the state sums for charge-conserving operators
\cite{GRS}. Here the mixed unitary can have arbitrary matrix
entries and the weight need not be diagonalizable. The formula
for two components recovers the signed linking number at a
suitable phase.

Section~\ref{sec:10} returns to three states. Allowing an
arbitrary plane crossing and an arbitrary line crossing, we
decide generation for every solution exchanging the two labels.
The nonmonomial local classes are two three-tori. The new phase
makes the trace obstruction on three strands alone insufficient
for the preceding proof. We compare two periodic braids using a
$3$-adic valuation, then exclude a symmetric-group summand at
seven strands by a bound on the sum of the transpositions.
Corollary~\ref{31} tests generation directly on the input
matrix using linear equations and the trace against the flip.

\section{Partial traces and invertible enhancements}\label{sec:2}

We use $\Tr$ for the ordinary trace, $\tr_m=\Tr/m$ on $m$-dimensional
spaces and $\Tr_j$ for the unnormalized trace \emph{over} site $j$.
For a unitary braid operator $M$ put
\begin{equation}\label{2.1}
 \Talg(M)=C^*\bigl\{\Tr_j p(M):j=1,2,\ p\in\C[x]\bigr\}
 \ \subseteq\ \End(V).
\end{equation}
This is the unital $*$-algebra generated by the indicated operators.
Powers below the degree of the minimal polynomial suffice.

\begin{proposition}\label{1}
The algebra $\Talg(M)$ is abelian. Its elements $A$ satisfy
\begin{equation}\label{2.2}
 M(A\otimes I)M^*=I\otimes A,\qquad
 M(I\otimes A)M^*=A\otimes I.
\end{equation}
For every polynomial $p$ the two partial traces of $p(M)$ agree.
If $V=\bigoplus_a V_a$ is the simultaneous eigenspace decomposition,
then
\begin{equation}\label{2.3}
 M(V_a\otimes V_b)=V_b\otimes V_a .
\end{equation}
Every $S\in GL(V)$ for which $[M,S\otimes S]=0$ commutes with $\Talg(M)$.
\end{proposition}

\begin{proof}
Let $D=p(M)$. Conjugation by $M_1M_2$ sends $M_1$ to $M_2$, so
\begin{equation}\label{2.4}
 M_2 D_1 M_2^*=M_1^* D_2 M_1 .
\end{equation}
Trace out the first site. On the left we obtain
$K=M(A\otimes I)M^*$ with $A=\Tr_1D$. Tracing out the first of the
two remaining sites gives $\Tr_1K=dA$, since on the right of
\eqref{2.4} the conjugation acts entirely on the sites being traced out.
The Hilbert--Schmidt orthogonal projection of $K$ onto
$I\otimes\End(V)$ is therefore $I\otimes A$. It has the same norm
as $K$, whence $K=I\otimes A$.

The inverse $M^*$ is a braid operator and $\C[M^*]=\C[M]$ by spectral
interpolation. Applying the first identity to $M^*$ gives the second.
Reflection of the three sites replaces $M$ by $FMF$, so both identities
hold for $\Tr_2D$ as well. They extend by multiplication and adjoints
to the algebra in \eqref{2.1}.

For $A\in\Talg(M)$ the sum $A\otimes I+I\otimes A$ commutes with $M$
and hence with $D$. Taking either partial trace of the commutator shows
that $A$ commutes with every generator in \eqref{2.1}. This proves
commutativity. Apply \eqref{2.2} to the minimal projections $E_a$ to
obtain \eqref{2.3}. Since $D$ commutes with $M$,
\[
 \Tr((E_a\otimes I)D)=\Tr((I\otimes E_a)D).
\]
The two partial traces are scalar on each $V_a$, so these equalities
identify them. Finally, conjugating $D$ by $S\otimes S$ conjugates its
partial traces by $S$. The same applies to $D^*$, which also belongs
to $\C[M]$.
\end{proof}

If $R=p(M)$ is itself a unitary braid operator, then
$\Talg(R)\subseteq\Talg(M)$. In particular $M$ exchanges the spectral
subspaces of $T=\Tr_2 R$ as in \eqref{2.3}. Thus a spectral projection of $T$ determines a subspace that
every polynomial preimage must transport.

\begin{theorem}\label{2}
For every finite-dimensional unitary braid operator $R$,
\begin{equation}\label{2.5}
 T=\Tr_1R=\Tr_2R,\qquad T^*T\ge I .
\end{equation}
If $T=tI$ and $R$ has operator Schmidt rank $r$, then
$|t|^2\ge d^2/r$.
\end{theorem}

\begin{proof}
Assume first that $T=tI$. On $\ell+1$ sites let
\[
 W_i=R_\ell R_{\ell-1}\cdots R_i\quad(1\le i\le\ell),
 \qquad q=d^\ell,\qquad E=\mathrm{id}_{M_q}\otimes\tr_d .
\]
For $i<j$ we can isolate the only crossing involving the last site.
Indeed, distant commutativity and successive applications of
$R_sR_{s-1}R_s^*=R_{s-1}^*R_sR_{s-1}$ give
\begin{align*}
 W_iW_j^*&=W_j R_{j-1} W_j^* R_{j-2}\cdots R_i,\\
 W_jR_{j-1}W_j^*
   &=(R_{\ell-1}\cdots R_{j-1})^* R_\ell
     (R_{\ell-1}\cdots R_{j-1}),
\end{align*}
where empty products equal the identity. Thus $E(W_iW_j^*)$ is
$t/d$ times a unitary.

The span of the slices $(f\otimes\mathrm{id})(R)$ for
$f\in\End(V)^*$ has dimension $r$, the operator Schmidt rank.
Take an orthonormal basis $B_1,\ldots,B_r$ of this span in the inner
product $\Tr(B^*C)$. Since
$W_i=R_\ell(D_i\otimes I)$ with $D_i$ acting on the first $\ell$ sites,
the same basis works for every $W_i$. Define
\[
 W_i=\sum_{a=1}^r A_{ia}\otimes B_a,\qquad
 J_i\xi=d^{-1/2}\sum_{a=1}^r A_{ia}^*\xi\otimes e_a
 \quad (\xi\in\C^q).
\]
Orthonormality gives $J_i^*J_j=d^{-1}\sum_a A_{ia} A_{ja}^*
=E(W_iW_j^*)$. In particular the $J_i$ are isometries
into a space of dimension $qr$. For $G=\sum_iJ_iJ_i^*$ we obtain
\begin{equation}\label{2.6}
 \Tr G=\ell q,\qquad
 \Tr G^2=\sum_{i,j}\|J_i^*J_j\|_{\rm HS}^2
 =\ell q\left(1+(\ell-1)\frac{|t|^2}{d^2}\right).
\end{equation}
Cauchy--Schwarz gives $(\Tr G)^2\le qr\Tr G^2$. Substituting
\eqref{2.6} yields $\ell\le r(1+(\ell-1)|t|^2/d^2)$. Divide by
$\ell$ and let $\ell$ tend to infinity to get $|t|^2\ge d^2/r\ge1$.

In general $T$ is normal by proposition~\ref{1}. If $Tv=tv$ on the
spectral subspace $V_t$, then $R$ restricts to a unitary braid
operator on $V_t^{\otimes2}$. Its partial trace is $tI_{V_t}$,
since the mixed blocks in \eqref{2.3} have zero partial trace.
The scalar estimate on each $V_t$ proves \eqref{2.5}.
\end{proof}

The bound in theorem~\ref{2} is sharp. On a site $\C^a\otimes\C^b$ let the crossing
act as the identity on the two $\C^a$ factors and flip the two
$\C^b$ factors. Then $d=ab$, $t=a$ and $r=b^2$.

For later use, write $R\simeq_{\rm br}R'$ when $\rho_{R,n}$
and $\rho_{R',n}$ are unitarily equivalent for every $n\ge2$.
This comparison retains the phases of the braid generators.

\begin{lemma}\label{3}
For any unitary braid operator $R$ on sites of dimension $d$,
\begin{equation}\label{2.7}
 \Tr_{V^{\otimes(h+1)}}(R_1 R_2\cdots R_h)=\Tr_V(T^h),
 \qquad T=\Tr_2 R,\quad h\ge1.
\end{equation}
In particular the indicated $d$ traces for $1\le h\le d$
determine the eigenvalue multiset of $T$.
\end{lemma}

\begin{proof}
By \eqref{2.2},
$(T^s\otimes I)R=R(I\otimes T^s)$. Tracing over the first
leg gives $T^{s+1}$. Begin with $s=0$ at the left end of the
word and successively trace out the first remaining leg.
After $h$ steps the last leg carries $T^h$, proving
\eqref{2.7}. Newton's identities recover the characteristic
polynomial from the first $d$ power sums.
\end{proof}

The partial trace already classifies the representation equivalence
of involutions \cite{LPW}. Below we use \eqref{2.7} to
recover the actual label spaces up to a site unitary, also in two
families whose operators can have infinite order.

For $H\in\End(V)$ put $L_\pm(H)=\Tr_2(R^{\pm1}(I\otimes H))$.
An invertible enhancement in the convention of Turaev \cite{Tur}
consists of $\mu\in GL(V)$ and $\alpha,\beta\in\C^\times$ satisfying
\begin{equation}\label{2.8}
 [R,\mu\otimes\mu]=0,\qquad
 L_+(\mu)=\alpha\beta I,\qquad L_-(\mu)=\alpha^{-1}\beta I .
\end{equation}
Invertibility permits cancellation of the weight on the untraced site
in the formulation with $R^{\pm1}(\mu\otimes\mu)$.

\begin{theorem}\label{4}
A unitary braid operator admits an invertible enhancement if and only if
$\spec T$ lies on a real line through the origin. Equivalently, there is
an $\alpha\in U(1)$ such that $T=\alpha^2T^*$. For either such
$\alpha$ and any $\beta\ne0$ a canonical choice is
\begin{equation}\label{2.9}
 \mu_0=\alpha\beta T^{-1}.
\end{equation}
All weights with the same parameters are $\mu=\mu_0+K$, where
\begin{equation}\label{2.10}
 K\in\ker L_+\cap\ker L_-,\qquad
 \det\mu\ne0,\qquad [R,\mu\otimes\mu]=0.
\end{equation}
In particular the weight is unique if $R$ has operator Schmidt rank $d^2$.
\end{theorem}

\begin{proof}
Suppose \eqref{2.8} holds. By proposition~\ref{1}, $\mu$ commutes
with $T$ and preserves each $V_t$. Write $d_t=\dim V_t$ and
$\mu_t=\mu|_{V_t}$. In the two weighted traces, a pair of different
labels has zero contribution by \eqref{2.3}. Trace the equations
on $V_t$, this time contracting the first site before the second.
The two partial traces on the pure block are $tI$ for $R$ and
$\bar t I$ for $R^*$. We obtain
\begin{equation}\label{2.11}
 t\Tr\mu_t=d_t\alpha\beta,\qquad
 \bar t\Tr\mu_t=d_t\alpha^{-1}\beta .
\end{equation}
Thus $t/\bar t=\alpha^2$ is independent of $t$. This gives
$|\alpha|=1$ and $t\in\alpha\R$ for every eigenvalue.

Conversely, $T$ is invertible by theorem~\ref{2}. If the spectrum lies
in $\alpha\R$, the weight \eqref{2.9} acts on $V_t$ by
$\alpha\beta/t$. Its tensor square commutes with $R$ by
\eqref{2.3}. On $V_t$ the two weighted traces are
$\alpha\beta I$ and $(\bar t/t)\alpha\beta I$, as required.
Subtracting the equations for $\mu_0$ gives \eqref{2.10}.
If $R=\sum_{a=1}^{d^2}A_a\otimes B_a$ is a minimal expansion, then
both lists are bases. The equality
$L_+(K)=\sum_a A_a\Tr(B_aK)=0$ forces $K=0$.
\end{proof}

The canonical weight is scalar exactly when $T$ is scalar. This
agrees with the Markov property of the unweighted trace studied
in \cite{Lec}. The possible weights vary even in local dimension two.
At $\alpha=\beta=1$ the identity crossing allows every invertible
matrix of trace one, including a single Jordan block. The flip allows
only $I$. The phased flip $F\operatorname{diag}(1,1,1,\ii)$ has partial
trace $\operatorname{diag}(1,\ii)$ and has no invertible enhancement.
In each case the criterion is unchanged by \eqref{1.2}, since the
partial trace transforms as $T\mapsto zSTS^*$.

\section{What the generating operations preserve}\label{sec:3}

The conjecture of \cite{GR} concerns presentations. A presentation
keeps a tower of finite-dimensional unital $*$-algebras
$\mathcal A_n$, a representation $\Phi_n$ on $V^{\otimes n}$ at each
level and a distinguished unitary $r\in\mathcal A_2$. The tower has
unital $*$-homomorphisms giving copies $x_j$ of $x\in\mathcal A_2$ on
adjacent positions. Distant copies commute. The copies $r_j$ satisfy
the braid relations in the tower. The representations respect inclusions,
so $\Phi_{n+1}(x)=\Phi_n(x)\otimes I$ for $x\in\mathcal A_n$.
The associated matrix is $R=\Phi_2(r)$. When the copies are realized
locally one also has $\Phi_n(r_j)=R_j$. We will keep track of the
steps that use only inclusion compatibility.

For a unitary braid operator $M$ write
\[
 D_n(M)=C^*(I,M_1,\ldots,M_{n-1})\subseteq\End(V^{\otimes n}).
\]
In particular $D_2(M)=\C[M]$. Two of the three starting presentations
use these braid-image algebras with their defining representations.
A monomial $M$ permutes the lines of an orthonormal product basis
$(x_i\otimes x_j)_{i,j}$ built from a single basis of $V$. A group-type
$M$ has the form
\begin{equation}\label{3.1}
 M(x_j\otimes y)=g_j y\otimes x_j\qquad(y\in V)
\end{equation}
for a basis $(x_j)$ and invertible operators $g_j$. This basis need
not initially be orthonormal.

The third starting algebra is the full twisted group-algebra tower
of \cite{GKRZ,GR} in the finite abelian case. For a finite abelian
group $H$, a normalized unitary $2$-cocycle $\nu$ and a bicharacter
$\tau$, the algebra $\mathcal A_n=T_n(H;\nu,\tau)$ has basis
$U_1^{h_1}\cdots U_{n-1}^{h_{n-1}}$ for $(h_1,\ldots,h_{n-1})\in H^{n-1}$.
Its generators are unitary, commute at distance greater than one and obey
\begin{equation}\label{3.2}
 U_j^gU_j^h=\nu(g,h)U_j^{g+h},\qquad
 U_j^gU_{j+1}^h=\tau(g,h)U_{j+1}^hU_j^g .
\end{equation}
Adjoining a zero coordinate gives the inclusions. The distinguished
element is a unitary $\sum_g f(g)U_1^g$ whose translates braid.
Write $\epsilon_n$ for the coefficient of the identity. It is a
normalized trace, as is also seen in the left regular representation.

The generated class is the smallest class of presentations containing
these inputs and closed under three operations \cite{GR}. An external
product tensors towers and
representations level by level, with the shuffle that groups the
sites of the two chains. The direct sum of
operators on $V_1,V_2$ retains their restrictions to $V_1^{\otimes 2}$
and $V_2^{\otimes 2}$, uses $F$ in \emph{both} mixed directions and
starts the braid-image tower of the sum. Finally, inside a tower
already obtained one can replace $r$ by
\[
 c^{-1/2}(a+t b),\qquad |t|=1,\quad c>0,\quad a,b\in\mathcal A_2 .
\]
Here $a^*a=aa^*=ce_0$ and $b^*b=bb^*=ce_1$ for complementary projections.
The mixed products with adjoints vanish and all coefficients of the
braid defect of $a+t b$ vanish as a polynomial in $t$. This internal
orthogonal sum retains the tower and its representation. In particular
the replacement need not lie in the algebra generated by the previous
distinguished element.

\begin{lemma}\label{5}
Up to the shuffle of tensor factors, a generated presentation has
ambient tower
\begin{equation}\label{3.3}
 T_\bullet(H;\nu,\tau)\otimes D_\bullet(M_1)\otimes\cdots
                 \otimes D_\bullet(M_s).
\end{equation}
Each $M_j$ is monomial, of group type or a direct sum.
The representation is the product of the given twisted representation
and the defining representations of the other factors, up to a common
change of site basis. In prime local dimension, the resulting matrix is
either a twisted coefficient solution in a representation of the tower
or a polynomial in a single such $M_j$.
\end{lemma}

\begin{proof}
Follow the construction backwards through each internal replacement
and split every external product. Stop on a branch at the first direct
sum encountered or at a starting presentation. In both cases the retained
tower is one of the factors listed. Twisted factors combine into one
by taking the direct product of the label groups and multiplying
their cocycles and bicharacters. The trivial group covers an absent
twisted factor. A local phase can be absorbed into $r$.

In prime dimension exactly one site factor has dimension greater
than one. A one-dimensional braid-image tower is scalar. Even if a
one-dimensional twisted representation has a larger abstract algebra,
its two-site image is scalar. If the only nontrivial site factor is
$M_j$, the two-site image is contained in $\C[M_j]$.
\end{proof}

For exclusions we allow any unitary element of the second algebra
of \eqref{3.3} whose copies braid in the tower. This enlargement
covers arbitrarily many internal replacements, including those that
couple different tensor factors.

\begin{lemma}\label{6}
In \eqref{3.3} put $W=\bigotimes_j V_j$ for the product of the
untwisted site spaces and $b=\dim W$. We use the conventions
$W=\C$ and $b=1$ for an empty product. Write $\eta_n$ for normalized
matrix trace in the given tensor-power representation. On the algebra
generated by $r_1,\ldots,r_{n-1}$ one has
\begin{equation}\label{3.4}
 \eta_n=\epsilon_n\otimes\tr_{b^n}.
\end{equation}
In particular the normalized traces of braid words are independent
of the twisted realization. Inclusion compatibility suffices.
\end{lemma}

\begin{proof}
The case $n=1$ is immediate. For $n\ge2$ embed a braid word $x$ in
level $N=2n-1$.
Use the defining representation on $W^{\otimes N}$ to work inside
$T_N\otimes\End(W^{\otimes N})$. For a normal ordered basis
element $U^h$ of $T_N$, conjugation by $U^h$ acts diagonally on that
basis by \eqref{3.2}. The average
\[
 E_N(y)=|H|^{1-N}\sum_{h\in H^{N-1}}U^h y (U^h)^*
\]
therefore discards every noncentral basis vector and fixes the
central ones. It cannot introduce any new occupied coordinate.
The map $E_N\otimes\tr_{b^N}$ is the normalized trace on each simple
matrix block, with values in the centre. Indeed it fixes the centre
and preserves the matrix trace on each block. In particular it is
unchanged by inner unitary conjugation, and every tracial state on
this ambient algebra factors through it.

The product $\delta=r_1\cdots r_{N-1}$ satisfies
$\delta r_j\delta^{-1}=r_{j+1}$ for $j<N-1$. Thus $x$ and
$\delta^{n-1}x\delta^{1-n}$ have the same central projection.
The first uses twisted coordinates $1,\ldots,n-1$ and the second
uses $n,\ldots,2n-2$. The two coordinate subspaces intersect only in
$\C I$. The common projection must therefore be the scalar
$(\epsilon_N\otimes\tr_{b^N})(x)I$. Both normalized traces in
\eqref{3.4} extend to the ambient algebra at level $N$, using
the twisted representation on the first factor for $\eta_N$.
Restriction and linearity give the claim.
\end{proof}

\begin{proposition}\label{7}
Suppose $R$ is obtained from \eqref{3.3} and every untwisted factor
has $\Talg(M_j)=\C I$. This includes an empty list of untwisted factors.
Then $\Tr R\ne0$. Moreover
\begin{equation}\label{3.5}
 A_R=\frac{(\Tr R)^2}{d}
 \quad\text{is an algebraic integer}
\end{equation}
under either of the following hypotheses.
\begin{enumerate}
\item The operator $R$ has finite order.
\item The number $A_R$ is real and, for a single $t\in\mathbb T$,
$\spec R\subseteq\mu_\infty\cup t\mu_\infty$, where
$\mathbb T=U(1)$ and $\mu_\infty$ is the group of roots of unity.
\end{enumerate}
Here $t$ may be transcendental. The conclusions only require
compatibility of the representations with the inclusions.
\end{proposition}

\begin{proof}
Write $r=\sum_g U_1^g\otimes K_g$ and retain $b$ from lemma~\ref{6}.
Each $K_g$ is a linear combination of tensor products of polynomials
in the $M_j$. The two partial traces of each such polynomial are
scalar. Taking traces factor by factor, then using linearity, gives
\[
 \Tr_1K_0=\Tr_2K_0=\frac{\Tr K_0}{b}I_W,\qquad
 \frac{\Tr K_0}{b^2}=\frac{\Tr R}{d^2}.
\]
The second equality follows from \eqref{3.4}.

First we prove nonvanishing. Give the twisted tower a local
realization on sites $\C[H]$ by putting
\[
 L_g e_x=\nu(g,x)e_{g+x},\quad D_g e_x=\tau(g,x)e_x,\quad
 U_j^g\longmapsto (L_g)_j(D_g)_{j+1}.
\]
The cocycle identity gives the multiplication law for $L_g$,
and $D_g L_h=\tau(g,h)L_hD_g$ gives the adjacent relation.
The resulting operator $\widetilde R$ on sites $\C[H]\otimes W$
is unitary and braids, since $r$ has these properties in the tower.
For $h=|H|$ the first partial trace is
\begin{equation}\label{3.6}
 \Tr_1\widetilde R=h I_h\otimes\Tr_1 K_0 .
\end{equation}
Indeed $\Tr L_g=0$ for $g\ne0$. If $\Tr R=0$, the right side
vanishes, contrary to theorem~\ref{2}.

Next put $x=\Phi_3(r_1)$ and $y=\Phi_3(r_2)$ in the original
representation. In a normal ordered term of $r_1r_2$ both twisted
coordinates must vanish to contribute to the identity coefficient.
Taking the traces over the two outer sites first, we obtain
\begin{equation}\label{3.7}
 \frac{\Tr(xy)}{d^3}
 =\frac{\Tr((K_0)_{12}(K_0)_{23})}{b^3}
 =\frac{\Tr((\Tr_1 K_0)(\Tr_2 K_0))}{b^3}
 =\left(\frac{\Tr R}{d^2}\right)^2 .
\end{equation}
Thus $\Tr(xy)=A_R$. We have used $x=R\otimes I$ by inclusion.
The calculation of the joint trace does not require identifying
$y$ with $I\otimes R$.

Decompose the unitary representation of $B_3$ into irreducible
summands. On one of dimension $m$, the elements $x,y$ are conjugate
because $(xy)x=y(xy)$. The element $xyx=yxy$ interchanges them
by conjugation, so its square $(xy)^3$ is scalar on the summand.
For any eigenvalue $w$ of $xy$ there, taking determinants gives
\begin{equation}\label{3.8}
 w^{3m}=\det((xy)^3)=(\det x)^6 ,
\end{equation}
where the determinants are on this summand. In the finite order case
every $w$ is a root of unity. Their sum proves \eqref{3.5}.

Under the second hypothesis $\det x=\zeta t^j$ with
$\zeta\in\mu_\infty$ and $0\le j\le m$. Choose a common multiple
$L$ of all the dimensions $m$ and one $s\in\mathbb T$ with $s^L=t$.
Equation \eqref{3.8} gives
\[
 w=\xi s^{2Lj/m},\qquad \xi\in\mu_\infty .
\]
The exponents are nonnegative integers. Since $A_R$ is real,
$\Tr(xy)=\Tr((xy)^{-1})$. For a cyclotomic integer ring
$\mathcal O=\Z[\zeta_N]$ containing all the $\xi$ we have
\[
 A_R=f(s)=g(s^{-1}),\qquad f,g\in\mathcal O[X].
\]
Let $n\ge1$ bound both degrees. Multiplication by $A_R$ preserves
the $\mathcal O$-span of $1,s,\ldots,s^{2n-1}$. For powers below
$n$ use $f(s)$ and for the others use $g(s^{-1})$. As an abelian
group this span is finitely generated and torsion-free, hence free.
The characteristic polynomial of the integral matrix of multiplication
annihilates $A_R$ upon application to $1$. This proves the claim.
\end{proof}

In particular, failure of any applicable test forces an untwisted
factor whose partial trace algebra is nontrivial. This gives a
one-site decomposition even when the final braid element couples
several factors of \eqref{3.3}.

The arithmetic test can be inconclusive. For instance, for two
identity blocks of sizes $3,6$ the quotient in \eqref{3.5} is
$45^2/9=225$. The following test uses multiplicities instead.
The estimate on irreducible dimensions is the conjugation form of
Scott's inequality \cite{Scott}. We include the argument and the
spectral overlap calculation. For the general classification of
low-dimensional irreducible representations of $B_3$ see \cite{TW}.

\begin{proposition}\label{8}
Suppose the tower and scalar trace algebras satisfy the hypotheses
of proposition~\ref{7}. Suppose also that the spectrum of $R$
lies in $\{1,t,-t\}$ and write $p_\lambda$ for the multiplicity of
$\lambda$ divided by $d^2$.
\begin{enumerate}
\item If $t\notin\R$ and both $t,-t$ occur, then $p_1\le 1/2$.
\item If $t=\pm1$ and $-1$ occurs, then $p_1\le3/4$.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $x,y$ as in proposition~\ref{7} and write $P_\lambda(x)$
for a spectral projection. We have
\begin{equation}\label{3.9}
 \tr_{d^3}\bigl(P_\lambda(x)P_\mu(y)\bigr)=p_\lambda p_\mu .
\end{equation}
Indeed $x=R\otimes I$ and $y$ is conjugate to $x$. Write each
projection as a polynomial in its own generator. In
\eqref{3.7} we may replace $r_1,r_2$ by the two different
polynomials evaluated at $r_1,r_2$. Their zero-coordinate
coefficients again have scalar partial traces. Taking the two outer
traces therefore gives the product of the individual normalized
traces, which proves \eqref{3.9}.

Restrict to any irreducible summand of dimension $m$. Put $A=xy$,
$B=xyx$ on that summand. Then $A^3=B^2$ is scalar, $Ax=B$ and
$BxB^{-1}=y$. Let $c(M)$ denote the complex dimension of the
commutant of $M$ on the summand. We claim
\begin{equation}\label{3.10}
 c(A)+c(x)+c(B)\le m^2+2 .
\end{equation}
On the space of $m\times m$ matrices let $g_1,g_2,g_3$ act by
conjugation by $A,x,B^{-1}$, respectively. These maps are unitary
for the Hilbert--Schmidt inner product, have product $I$ and have
only scalar common fixed points. In fact $x,A$ generate $x,y$.
Put $W_i=\operatorname{im}(I-g_i)$. The map on $\bigoplus W_i$
given by
\[
 (w_1,w_2,w_3)\longmapsto w_1+g_1 w_2+g_1g_2 w_3
\]
has rank $m^2-1$. Orthogonality to $W_1$ forces a fixed vector
of $g_1$, and orthogonality to the next two terms then forces
invariance under $g_2,g_3$ in turn. The kernel contains all triples
$((I-g_i)w)_{i=1}^3$ by telescoping, a space also of dimension
$m^2-1$. Thus $\sum_i\dim W_i\ge2m^2-2$, giving
\eqref{3.10}.

A unitary with at most $j$ eigenvalues has commutant dimension
at least $m^2/j$, by summing the squares of the multiplicities.
For $A,x,B$ we may take $j=3,3,2$. Hence $7m^2/6\le m^2+2$
and $m\le3$. If $m=3$, the minimal dimensions $3,3,5$ already
sum to $11$. Thus $A,x$ have simple spectra and $B$ has
multiplicities $2,1$. In particular $m=3$ is impossible if
$t=\pm1$.

For nonreal $t$ choose $v\in\{t,-t\}$ with $\operatorname{Re}v\ge0$.
For real $t$ take $v=-1$. We bound the contribution to
$\Tr(P_v(x)P_1(y))$ in relation to $\Tr P_v(x)$ on each summand.
The former vanishes if $1$ or $v$ is absent, which includes $m=1$.

If $m=2$ and both occur, put $P=P_1(x)$ and $Q=P_1(y)$. These are
distinct rank-one projections by irreducibility. Substituting
$x=vI+(1-v)P$, $y=vI+(1-v)Q$ in the braid relation gives
\[
 (1-v)\bigl(v+(1-v)^2\Tr(PQ)\bigr)(P-Q)=0,
\]
using $PQP=\Tr(PQ)P$ and the analogous identity for $QPQ$.
Thus the contribution is $1-|1-v|^{-2}$. This is at most $1/2$
for $\operatorname{Re}v\ge0$ and is $3/4$ for $v=-1$.

If $m=3$, work in the eigenbasis of $x$ ordered as $1,t,-t$.
Write $B=\beta(I-2ww^*)$ with $w$ a unit vector, and put
$q_j=|w_j|^2$ for the three eigenvalue labels. Since $A^3$ is
scalar and $A$ has three distinct eigenvalues, $\Tr A=0$.
From $A=Bx^{-1}$ we obtain
\[
 0=1-2q_1+t^{-1}\bigl((1-2q_t)-(1-2q_{-t})\bigr).
\]
The numbers $1,t^{-1}$ are linearly independent over $\R$.
Hence $q_1=1/2$ and $q_t=q_{-t}=1/4$. As $P_1(y)=BP_1(x)B^*$,
the contribution is $4q_1q_v=1/2$.

In both nonzero cases $P_v(x)$ has rank one on the summand.
Sum over the summands with multiplicity and divide by $d^3$.
Equation \eqref{3.9} gives $p_v p_1\le p_v/2$ in the
nonreal case and $p_v p_1\le 3p_v/4$ in the real case.
The assumptions guarantee $p_v>0$.
\end{proof}

The bounds allow equality. On two one-dimensional labels take
both pure crossings equal to one and both mixed flips multiplied
by $t$. This operator is monomial, with scalar partial traces of
all powers, since the labels occur symmetrically. The multiplicity
of one is two for nonreal $t$ and three for $t=\pm1$.

There is a shorter test if the two tower generators actually act
as $R\otimes I$ and $I\otimes R$. Under the same scalar algebra
hypothesis, the factorization in \eqref{3.9} holds by linearity
for $p(x)$ and $p(y)^*$, without any restriction on the spectrum
of $R$. Indeed its proof uses only the polynomial expansion in
the tower. Putting $D=p(R)$ and $T_D=\Tr_2 D=\Tr_1 D$, the two
outer traces now give
\[
 \Tr(T_DT_D^*)=\Tr(D_1D_2^*)=\frac{|\Tr D|^2}{d}
             =\frac{|\Tr T_D|^2}{d}.
\]
Equality in Hilbert--Schmidt Cauchy--Schwarz with $I$ forces $T_D$
to be scalar. Thus $\Talg(R)=\C I$ in this setting. The preceding
two propositions also treat presentations for which we assume only
inclusion compatibility and cannot identify the second matrix with
$I\otimes R$.

\section{Which mixed crossings are possible?}\label{sec:4}

Let $V=A\oplus B$ be an orthogonal sum with both summands nonzero.
We abbreviate $A\otimes B$ to $AB$ in words of labels. Fix unitary
braid operators $R_A,R_B$ on $AA,BB$. We require strict exchange
of the two different labels. With $F_{AB}:AB\to BA$ the ordinary
flip, the data are
\begin{equation}\label{4.1}
 \begin{gathered}
 C:AB\longrightarrow BA,\qquad D:BA\longrightarrow AB,\\
 U_0=F_{AB}^* C,\qquad M=DC,\qquad
 C=F_{AB}U_0,\qquad D=MU_0^*F_{AB}^* .
 \end{gathered}
\end{equation}
All maps in \eqref{4.1} are unitary. In this section $M$
denotes the double crossing. The problem of gluing the pure blocks
has a general formulation in \cite{MM}. We give the reduction for
strict exchange here to isolate the variables needed below.

Use the following two rows, with $T\in\End(AB)$ and
$L(T)=T_{13}$ in either row. The first and third factors are
always ordered $A,B$.
\begin{equation}\label{4.2}
\begin{array}{c|ccc}
 \text{space}&P&Q(T)&S\\ \hline
 AAB & R_A\otimes I_B & I_A\otimes T & F_{AA}\otimes I_B\\
 ABB & I_A\otimes R_B & T\otimes I_B & I_A\otimes F_{BB}
\end{array}
\qquad L(T)=S Q(T)S .
\end{equation}

\begin{proposition}\label{9}
The four blocks define a braid operator exactly when, in both rows
of \eqref{4.2},
\begin{align}
 [P,L(U_0)Q(U_0)]&=0,\label{4.3}\\
 Q(U_0)^*L(M)Q(U_0)&=P Q(M)P^*,\label{4.4}\\
 [Q(M),P Q(M)P]&=0.\label{4.5}
\end{align}
For fixed $U_0$ the linear condition \eqref{4.4} defines a
unital $C^*$-subalgebra of $\End(AB)$. Every forward crossing
satisfying \eqref{4.3} admits $D=\lambda C^*$ for all
$\lambda\in\mathbb T$. If $R_A$ and $R_B$ are scalar, the full
space of pairs is
\begin{equation}\label{4.6}
 \{(F_{AB}U_0,\lambda U_0^*F_{AB}^*)\mid
 U_0\in U(AB),\ \lambda\in\mathbb T\}.
\end{equation}
\end{proposition}

\begin{proof}
Set $W=DF_{AB}=MU_0^*$. Identify each three-letter space with
the corresponding ordered space of \eqref{4.2} by ordinary
flips preserving the relative order of equal letters. After these
identifications, the six mixed braid relations read
\[
\begin{array}{cc|l}
 AAB&ABB&[P,L(U_0)Q(U_0)]=0\\
 ABA&BAB&L(W)P L(U_0)=Q(U_0)P Q(W)\\
 BAA&BBA&[P,Q(W)L(W)]=0 .
\end{array}
\]
For instance, on $ABA$ the path beginning on the left uses
$C\otimes I_A$, then $I_B\otimes R_A$, then $D\otimes I_A$.
In the ordered coordinates the first and last maps use the outer
pair, giving $L(W)P L(U_0)$. The other path uses the adjacent $AB$
pair. On $BAB$ the roles of the two paths are interchanged. On
$AAB$ and $ABB$ the forward exchanges first meet the adjacent
pair, then the outer pair, with the pure crossing either before
or after them. The reverse exchanges on $BAA$ and $BBA$ encounter
the pairs in the opposite order.

The first commutator gives
$L(U_0)^*P L(U_0)=Q(U_0)P Q(U_0)^*$.
Substitution into the middle relation and cancellation of
$Q(U_0)^*$ on the right give
$L(M)Q(U_0)P=Q(U_0)P Q(M)$. This is \eqref{4.4}.
Writing $X=Q(M)$, we now have
\[
 Q(W)L(W)
 =X Q(U_0)^*L(M)L(U_0)^*
 =X P X P^* (L(U_0)Q(U_0))^* .
\]
The last factor commutes with $P$, so the remaining relation is
$P X P X=X P X P$. Every step is reversible. In particular the last
factor in $P Q(M)P$ in \eqref{4.5} is $P$ even for a
non-self-adjoint pure crossing.

By \eqref{4.2}, \eqref{4.4} says that $Q(M)$ commutes
with the unitary $S Q(U_0)P$. The inverse images of these two
commutants under the corresponding unital $*$-homomorphisms $Q$
are unital $C^*$-algebras. Their intersection has the same property.
Scalar $M$ solves both completion conditions.

For scalar pure blocks, \eqref{4.3} is automatic.
The first row of \eqref{4.4} gives
$M_{13}=I_A\otimes (U_0 M U_0^*)$. This operator acts trivially on
both the first and the second legs, so $M\in I_A\otimes\End(B)$.
The second row gives $M_{13}=(U_0 M U_0^*)\otimes I_B$ and forces
$M\in\End(A)\otimes I_B$. The intersection consists of scalars.
This proves \eqref{4.6} including necessity.
\end{proof}

\begin{lemma}\label{10}
For scalar double crossing $M=t^2I$, $t\in\mathbb T$, the unitary
equivalence class of $\rho_{R,n}$ at each $n$ depends only on
$R_A,R_B,t^2$. One can choose coordinates in which a positive
crossing of unlike labels contributes $t$ in either direction.
An equal pair acts by its pure crossing on the corresponding
consecutive occurrences of that label.
\end{lemma}

\begin{proof}
Put $C_0=t^{-1}C$, so $D=t C_0^*$. For each label word $w$ with
$p$ occurrences of $A$ and $q$ of $B$, sort $w$ to $A^pB^q$ by
successively replacing $BA$ with $AB$ via $C_0^*$. The number of
inversions decreases by one at each step. Two available moves are
disjoint, so doing both gives the same map in either order. Induction
on the number of inversions gives a well-defined unitary $S_w$.

Use a separate copy of the ordered tensor product for each word.
By choosing a specified inversion first, a $BA$ crossing acts as
$tI$ between copies. Inverting the sorting step gives the same
conclusion for $AB$. For an adjacent equal pair, sort while keeping
it together. Passing it across a different letter requires two
successive moves. The identity \eqref{4.3} lets its pure
crossing pass through those two moves, since the reverse of the
two forward maps is their adjoint up to a scalar. All other moves
are disjoint from the pair. This proves the asserted action in
sorted coordinates. Choosing the other square root changes $S_w$
by the sign of the inversion count, which again intertwines the
two descriptions.
\end{proof}

The direct sum of the $S_w$ acts on a whole tensor power. It need
not be the tensor power of a single-site change of basis. We will
use this distinction even when all generators are involutions.

\section{A Bell plane and a line}\label{sec:5}

On $W=\C^2$ put
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&-\ii\\\ii&0\end{pmatrix},\qquad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Write $P=X\otimes Z$, $Q=Z\otimes X$ and
\begin{equation}\label{5.1}
 B_s=\frac{I+s\ii P}{\sqrt2}\quad(s=\pm1),\qquad B=B_+ .
\end{equation}
These are Bell braid operators up to the choice of Pauli axes
\cite{Dye,FRW}. Indeed $P_i^2=I$ and $P_1P_2=-P_2P_1$, so the
braid defect of $aI+bP$ equals $b(a^2+b^2)(P_1-P_2)$.
Each $B_s$ is unitary. In the tower \eqref{3.2} one may take
$H=\Z/2$, $\nu=1$, $\tau(1,1)=-1$ and represent the nonidentity
generator at site $i$ by $P_i$.

\begin{lemma}\label{11}
If $N$ is a unitary braid operator on $W^{\otimes2}$ and
$P\in\C[N]$, then $N=z B_s$ for some $|z|=1$ and $s=\pm1$.
\end{lemma}

\begin{proof}
Use \eqref{2.4} with $M=N$ and $D=P$. One side has first factor
$X$ and the other has last factor $Z$. Their common value therefore
has the form $X\otimes H\otimes Z$, with $H$ a self-adjoint involution.
Consequently
\begin{equation}\label{5.2}
 N(Z\otimes I)N^*=H\otimes Z,\qquad
 N^*(I\otimes X)N=X\otimes H .
\end{equation}
As $N$ commutes with $P$, each right side anticommutes with $P$.
Thus $H$ anticommutes with both $X$ and $Z$, forcing $H=sY$.

The matrix $B_s$ implements both identities in \eqref{5.2}. It follows
that $B_s^*N$ commutes with $P$, $Z\otimes I$ and $X\otimes Y$.
In the Pauli tensor basis their common commutant is spanned by $I,Q$.
In fact commuting with $Z\otimes I$ allows only $I,Z$ on the first leg.
The other two tests then leave $I,X$, respectively, on the second.
A unitary in this span has two eigenphases, so up to a common phase
\[
 N=B_s(\cos\theta\,I+\ii\sin\theta\, Q).
\]
Every $P_i$ commutes with every $Q_j$, and $Q_1,Q_2$ anticommute.
Cancelling the $B_s$ braid products gives
$\sin\theta(\cos^2\theta-\sin^2\theta)=0$. If the second factor
vanishes, the extra unitary is a phase times
$(I+t\ii Q)/\sqrt2$ with $t=\pm1$. All four joint sign spaces
$P\xi=u\xi$, $Q\xi=v\xi$ occur, since
$\Tr((I+uP)(I+vQ)/4)=1$ for $u,v=\pm1$. On them $N$ acts by a
common phase times $\exp(\ii\pi(su+tv)/4)$. The two spaces with
$su+tv=0$ have the same $N$-eigenvalue and opposite $P$-eigenvalues.
This is impossible for $P\in\C[N]$. Hence $\sin\theta=0$.
\end{proof}

Let $L=\C\ell$ with $\|\ell\|=1$ and $V=W\oplus L$. The fixed
pure crossings are $B$ and $I_L^{\otimes2}$. For $e\in\{0,1\}$
and $u,v\in\mathbb T$ put
\begin{equation}\label{5.3}
 \begin{aligned}
 R_{e,u,v}|_{WW}&=B,& R_{e,u,v}|_{LL}&=I,\\
 R_{e,u,v}(w\otimes\ell)&=u\,\ell\otimes Y^e w,&
 R_{e,u,v}(\ell\otimes w)&=v\,Y^e w\otimes\ell .
 \end{aligned}
\end{equation}
We also consider an enlarged rule. At every direct sum one may
multiply the two mixed flips by arbitrary independent unit scalars.
The sum still starts its own braid-image tower. All other rules
are as in section~\ref{sec:3}.

\begin{theorem}\label{12}
The operators \eqref{5.3} are exactly the unitary braid
operators with the stated pure blocks and strict exchange of $W,L$.
Their local classes form two disjoint two-tori, with no identification
of distinct triples $(e,u,v)$. The class of $R_{e,u,v}$ meets
$\cG_3$ exactly when $e=0$ and $u=v$. Under the enlarged rule
the necessary and sufficient condition is $e=0$.
\end{theorem}

\begin{proof}
Identify $WL,LW$ with $W$ using $\ell$. The forward condition
\eqref{4.3} for $WWL$ becomes $[C\otimes C,X\otimes Z]=0$.
Equality of the nonzero simple tensors gives
$CXC^*=cX$ and $CZC^*=c^{-1}Z$. Squaring yields $c=\pm1$.
For $c=1$ the commutant of $X,Z$ consists of scalars. For $c=-1$
the matrix $YC$ lies in the same commutant. Thus $C=uY^e$.
In \eqref{4.4} the map $Q(U_0)$ acts on the second plane
and $L(M)$ on the first. We obtain
\[
 B(I\otimes M)B^*=M\otimes I.
\]
The partial trace over the second plane on the left is
$(\Tr M)I$. Indeed the two diagonal terms in the expansion have
second factors $M,ZMZ$ and the commutator term has second factor
$[Z,M]$. The right side gives $2M$. Hence $M=uvI$ for a phase
$v$, and $D=MC^*=vY^e$. The line condition is automatic, and
proposition~\ref{9} proves sufficiency.

For $R=R_{e,u,v}$ the two mixed blocks change the traced label,
so only the pure blocks contribute to $\Tr R$ and $T$. Also
$B^2=\ii P$ is traceless. Consequently
\begin{equation}\label{5.4}
 T=\sqrt2 I_W\oplus I_L,\qquad
 \Tr R=1+2\sqrt2,\qquad \Tr R^2=1+4uv .
\end{equation}
The transformation $T\mapsto zSTS^*$ in \eqref{1.2} forces
$z=1$ and preservation of $W,L$. The plane symmetry group is
$\mathbb T I\cup\mathbb T Y$ by the computation for $C$.
These symmetries commute with $Y^e$ and the line phase cancels.
The parameters are therefore unchanged. The parametrization is
continuous, and a continuous bijection from a compact space to
its image in the Hausdorff orbit space of a compact group is a
homeomorphism.

We next exclude other presentations. For $t^2=uv$ the mixed
eigenvalues are $t,-t$, and the pure ones are roots of unity.
The second test of proposition~\ref{7} applies to a putative
twisted presentation, even when $uv$ has infinite order. It gives
a contradiction since
\[
 A_R=3+\frac{4\sqrt2}{3},\qquad
 N_{\Q(\sqrt2)/\Q}(A_R)
 =\left(3+\frac{4\sqrt2}{3}\right)\left(3-\frac{4\sqrt2}{3}\right)
 =\frac{49}{9}.
\]
The norm of an algebraic integer is a rational integer. We may
absorb any common phase into the tower element before applying
the test.

By lemma~\ref{5} the remaining alternative in prime dimension is $R=p(M)$, absorbing the basis
change into $M$ and the phase into $p$. We must recover the labels of $R$ from the unknown $M$. Indeed, $T=\Tr_2 p(M)$ is an element of $\Talg(M)$. So are
\[
 E=\frac{T-I}{\sqrt2-1},\qquad I-E ,
\]
the projections onto $W,L$. Applying both identities of \eqref{2.2}, multiplying them and cancelling the adjacent $M^*M$ gives
\[
 M(E_a\otimes E_b)M^*=E_b\otimes E_a
 \quad(E_a,E_b\in\{E,I-E\}).
\]
Thus $M$ exchanges these labels even if its simultaneous spectral decomposition is finer. In particular $W^{\otimes2}$ reduces $M$. Its restriction $N$ satisfies the braid
relation on $W^{\otimes3}$, and $p(N)=B$ implies $P\in\C[N]$.
By lemma~\ref{11}, $N=zB_s$.

Suppose first that $M$ is monomial in a product basis built from
$(x_j)$. Set $w_j=Ex_j$. These vectors span $W$ because the $x_j$ span $V$ and $E$ maps
$V$ onto $W$. No orthogonality of their nonzero projections is
assumed. Since $M$ commutes with $E\otimes E$, a monomial
relation $M(x_j\otimes x_k)=c\,x_{j'}\otimes x_{k'}$ gives
\[
              zB_s(w_j\otimes w_k)=c\,w_{j'}\otimes w_{k'} .
\]
If both inputs are nonzero then so are both output factors, by
unitarity of the restriction. The image of
each nonzero $w_j\otimes w_k$ under $B_s$ must be proportional to
some $w_{j'}\otimes w_{k'}$. For nonzero $a,b\in W$, the tensor
\[
 a\otimes b+s\ii Xa\otimes Zb
\]
has rank one only if $a$ is an $X$-eigenvector or $b$ is a
$Z$-eigenvector. In coordinates its determinant is $s\ii\,\det[a,Xa]\det[b,Zb]$, by writing the coefficient matrix as $[a,Xa]\,\mathrm{diag}(1,s\ii)[b,Zb]^{\rm T}$. If one nonzero $w_j$ fails the $X$ test, fix it in the first slot and vary $k$ in the second. Every nonzero $w_k$ must then pass the $Z$ test. Thus either all nonzero projected vectors are $X$-eigenvectors or all are $Z$-eigenvectors. In the first case
take $Xw_j=\epsilon w_j$. The second output factor
$(I+s\ii\epsilon Z)w_k$ has nonzero components in both $X$-lines,
as $Z$ interchanges them. This is a contradiction. In the second
case the same argument uses $X$ on the first output factor.

For group type choose $x_j$ from \eqref{3.1} with $w_j\ne0$.
Projecting that identity for all $y\in W$ gives
$B_s(w_j\otimes W)\subseteq W\otimes w_j$. If $w_j$ is not an
$X$-eigenvector, choose $y$ outside the two $Z$-lines to get rank
two. If it is, the image is $w_j\otimes W$. Both conclusions
contradict the inclusion.

Finally let $M$ be a direct sum and let $D_0$ project onto one
of its proper nonzero summands. The rotations $\exp(\ii sD_0)$
are local symmetries of $M$ and of $p(M)$. By \eqref{5.4} they
preserve $W,L$. The identity component of the plane symmetry
group acts by scalars, so the projection $D_0|_W$ is zero or the
identity. The summands must be $W,L$. On the two mixed spaces
of the direct sum $M^2$ is a common scalar. Polynomial division
therefore gives $p(M)=aI+bM$ there with the same $a,b$ on both
spaces. Strict exchange forces $a=0$. Thus $e=0$, and for the
ordinary sum the two flip coefficients must coincide.

Conversely, for $e=0$ and $u=v$ take the ordinary direct sum of
$u^{-1}B$ and $u^{-1}I_L^{\otimes 2}$ and multiply the result
by $u$. The first block is a twisted coefficient solution as in
\eqref{5.1}, and the line block is monomial. With independent
flip phases all pairs with $e=0$ are available directly.
\end{proof}

\begin{corollary}\label{13}
Two operators in \eqref{5.3} yield unitarily equivalent
representations at every level if and only if they have the
same $\lambda=uv$. For each $\lambda$ this leaves two circles
of local classes. Exactly two points among them meet the original
generated class. At any fixed level $n\ge2$ the image is finite
exactly when $\lambda$ is a root of unity.
\end{corollary}

\begin{proof}
The trace of the square in \eqref{5.4} recovers $\lambda$ at
level two. Lemma~\ref{10} gives the converse. By
theorem~\ref{12} the generated points have $e=0$ and
$u=v=\pm\sqrt\lambda$.

If $\lambda$ has infinite order, the square of a generator already
has infinite order. Otherwise $t$ in lemma~\ref{10} is a
root of unity. To see finiteness on $p$ plane letters, write
$P_j=X_j Z_{j+1}$, $1\le j<p$. The group generated by the $P_j$
and $\ii I$ is finite, since the $P_j$ square to $I$ and commute
or anticommute. Conjugation by $B_j$ sends each $P_h$ to $P_h$
or $\ii P_jP_h$. This finite group is normal in the group
generated by the $B_j$ and $\ii I$, as $B_j^2=\ii P_j$. The
quotient is a quotient of the symmetric group on $p$ letters.
For $p=0,1$ there are no plane generators. In sorted coordinates
there are only finitely many word permutations, phases and
plane matrices. This proves finiteness.
\end{proof}

\begin{corollary}\label{14}
Fix $\lambda\in\mathbb T$. Among \emph{all} three-state unitary
braid operators $R$, the representation class of $R_{0,1,\lambda}$
is specified by
\begin{equation}\label{5.5}
 \spec T=\{\sqrt2,\sqrt2,1\}\quad\text{with multiplicities},
 \qquad \Tr(R^2)=1+4\lambda .
\end{equation}
Modulo one-site unitary conjugation it consists of the two circles
$R_{e,u,\lambda/u}$. Together with $\Tr(R^2)$, the three cycle
traces of lemma~\ref{3} test membership in this entire class.
\end{corollary}

\begin{proof}
Necessity follows from \eqref{5.4} and lemma~\ref{3}.
Conversely the spectral spaces of the normal $T$ give a plane
and a line. Proposition~\ref{1} supplies strict exchange, and
the pure partial traces are $\sqrt2 I$ and $1$. Thus the line
crossing is fixed. On the plane the two-state normal forms
\cite{Dye,CL,Lec} are monomial or, up to a phase and simultaneous
unitary basis change, $(I+\ii Z\otimes Y)/\sqrt2$.
In a monomial basis both diagonal entries of the one-site partial
trace would equal $\sqrt2$. Each is the sum of two diagonal entries
of the monomial matrix, so all four entries would have to be
nonzero. A diagonal braid operator is scalar, since for its
diagonal entries $r_{ij}$ the braid equation gives
$r_{ij}^2r_{jk}=r_{jk}^2r_{ij}$ for every $i,j,k$. The scalar
case has partial trace of modulus two, a contradiction.

For the other normal form, the partial trace fixes the phase to
one. The site unitary $(I-\ii(X+Y+Z))/2$ cyclically permutes
$X,Y,Z$ by conjugation, sending $Z\otimes Y$ to $X\otimes Z$.
Theorem~\ref{12} now gives \eqref{5.3}, and the last trace in
\eqref{5.5} fixes $uv$. Corollary~\ref{13}
gives sufficiency.
\end{proof}

In particular $R_{0,1,-1}$ and $R_{1,1,1}$ have eighth power
$I$. The first is outside the original class and is equivalent
at every braid level to $R_{0,\ii,\ii}$. The second is outside
even the enlarged class and is equivalent at every braid level
to $R_{0,1,1}$. The two examples themselves have different
values of $\lambda$.

For every $R_{e,u,v}$ the unique weight at $\alpha=\beta=1$ is
\begin{equation}\label{5.6}
 \mu_0=2^{-1/2}I_W\oplus I_L .
\end{equation}
Existence follows from theorem~\ref{4}. For uniqueness, $\mu$ must
preserve the two eigenspaces in \eqref{5.4}. Write $H=\mu|_W$.
Compatibility on the plane gives
$HXH^{-1}\otimes HZH^{-1}=X\otimes Z$.
The two factors are proportional to $X,Z$ with reciprocal constants.
Squaring shows that both constants are the same sign. In the positive
case $H$ commutes with both Pauli matrices and is scalar. In the
negative case $YH$ commutes with both, so $H$ is a multiple of $Y$
and has trace zero. This contradicts \eqref{2.11}. The two block
traces in \eqref{2.11} now force \eqref{5.6}.

\section{Scalar blocks and the tensor factor carrying the labels}\label{sec:6}

Let $a=\dim A$, $b=\dim B$, $2\le a\le b$, $d=a+b$, and let $P,Q$
project onto $A,B$. By \eqref{4.6} the whole family for
fixed scalar pure blocks can be written as
\begin{equation}\label{6.1}
 \begin{aligned}
 R(t,U)|_{AA}&=\alpha_0 I,& R(t,U)|_{BB}&=\beta_0 I,\\
 R(t,U)|_{AB}&=t F_{AB} U,& R(t,U)|_{BA}&=t U^*F_{AB}^* ,
 \end{aligned}
 \qquad t\in\mathbb T,\quad U\in U(AB).
\end{equation}
The scalars $\alpha_0,\beta_0$ have modulus one. In
\eqref{4.1} we have $U_0=tU$ and $M=t^2I$. The simultaneous
change $(t,U)\mapsto(-t,-U)$ leaves $R$ unchanged.
A one-dimensional summand would make every such solution monomial.
Indeed the mixed parameter is then a unitary on the other summand.
Diagonalize it there to obtain phased flips on mixed pairs and
scalar actions on pure pairs. With both sizes at least two we
study the following choices
\begin{equation}\label{6.2}
\begin{array}{c|c|c|c}
 &\text{dimensions}&(\alpha_0,\beta_0)&T=\Tr_2 R(t,U)\\ \hline
 \text{equal}&a=b=k\ge2&(\ii,-\ii)&\ii k(P-Q)\\
 \text{unequal}&2\le a<b&(1,1)&aP+bQ .
\end{array}
\end{equation}
Both rows have distinct partial trace eigenvalues. Direct block
calculation gives, with $F$ now the flip on $VV$,
\begin{equation}\label{6.3}
 \begin{aligned}
 \Tr R&=a^2\alpha_0+b^2\beta_0,&
 \Tr R^2&=a^2\alpha_0^2+b^2\beta_0^2+2ab\,t^2,\\
 \Tr(FR)&=a\alpha_0+b\beta_0+2t\operatorname{Re}\Tr U .
 \end{aligned}
\end{equation}
At $U=I$ divide both pure blocks by $t$, form their ordinary
direct sum and multiply by $t$. This gives a generated representative
up to phase. By lemma~\ref{10}, at fixed $t$ every parameter
$U$ has the same braid representations as this representative
$R(t,I)$. In sorted coordinates there are only permutations of
word spaces and scalar factors in $\langle\alpha_0,\beta_0,t\rangle$.
Thus for each $n\ge2$ the image is finite if $t$ is a root of unity.
The converse follows by squaring a generator on a mixed pair.

The involutions of interest are
\begin{equation}\label{6.4}
 S_U=
 \begin{cases}
 -\ii R(\ii,U) &\text{in the equal case},\\
 R(1,U)&\text{in the unequal case}.
 \end{cases}
\end{equation}
Their forward and backward crossings are $F_{AB}U$ and its adjoint.
Both have pure block $I$ on $AA$, while the block on $BB$ is
$-I$ and $I$, respectively. Hence $S_U=S_U^*=S_U^{-1}$. At every
level the representation factors through the symmetric group
and is unitarily equivalent to the ordinary direct sum model $S_I$.

\subsection{Recovering the entire representation class}\label{sec:6.1}

The fixed-splitting family also describes an intrinsic subset of
the full solution space. No splitting is assumed in the next result.

\begin{theorem}\label{15}
Fix either row of \eqref{6.2} and $t\in\mathbb T$.
For any $R\in\cY_d$, the following conditions are equivalent.
\begin{enumerate}
\item $R\simeq_{\rm br}R(t,I)$.
\item The partial trace has eigenvalues $a\alpha_0,b\beta_0$
of multiplicities $a,b$ respectively, and
$\Tr(R^2)=a^2\alpha_0^2+b^2\beta_0^2+2ab\,t^2$.
\item In some orthogonal splitting of $V$ into summands of
dimensions $a,b$ the operator is $R(t,U)$ for a unitary $U$.
\end{enumerate}
This representation class is a compact connected smooth manifold
of real dimension $2ab+a^2b^2$. For each of the two involutions $S_I$ defined by \eqref{6.4}, the representation class of $S_I$ is a connected component of the space of unitary involutive braid operators.
\end{theorem}

\begin{proof}
The first condition implies the second by \eqref{6.3} and
lemma~\ref{3}. Conversely take the two eigenspaces as
$A,B$. They are orthogonal by normality. Proposition~\ref{1}
gives strict exchange. As the mixed maps have zero partial trace,
the restrictions to $AA,BB$ have ordinary traces $a^2\alpha_0$
and $b^2\beta_0$. Each saturates the modulus bound for the trace
of a unitary of the corresponding size. Equality in the triangle
inequality puts all its eigenvalues at the prescribed phase, so
each pure restriction is scalar. By proposition~\ref{9}
the double crossing is scalar. The trace of the square fixes it
to be $t^2I$. Extracting $U=t^{-1}F_{AB}^*C$ proves the third
condition, and lemma~\ref{10} proves the first.

The ordered splitting is specified by its first summand in the
complex Grassmannian of $a$-planes in $\C^d$. Above each such
summand the possible $U$ form the unitary group of $A\otimes A^\perp$.
In local orthonormal frames this gives a smooth bundle with fibre
$U(ab)$. Its map to the solution space is injective and has a
smooth inverse on its image. Indeed the first projection is
$(T-b\beta_0 I)/(a\alpha_0-b\beta_0)$ and the mixed block recovers
$U$ in those frames. The base and fibre are compact and connected
of dimensions $2ab$ and $a^2b^2$, respectively.

A common phase changes both operators in a representation comparison
by the same character. Thus the bundle description also applies
to $S_I$. Its whole class consists of involutions, already by
equivalence at level two. To prove it is open in the involutive
locus, take an involution close to any point in this class.
The self-adjoint partial trace has two separated spectral clusters
of ranks $a,b$. Their projections vary continuously, for instance
by the contour formula for spectral projections. The exchange
law applies to the cluster projections, since they belong to the
partial trace algebra. Identify the nearby subspaces by continuous
local orthonormal frames. Each pure restriction is an involution
close to its original sign times the identity. The opposite sign
would give distance two, so each pure block is unchanged. The
reverse crossing is the adjoint of the forward one. This puts
the nearby involution in the same bundle by \eqref{6.4}.
The bundle is also closed by compactness, and connectedness
proves the component assertion.
\end{proof}

In particular, equality of the $d$ cycle traces \eqref{2.7}
and the single trace of the square suffices for membership in any
of the classes in theorem~\ref{15}. In the $2+3$ case
the component has real dimension $12+36=48$ before taking the
local quotient.

\subsection{Local parameters and regularity}\label{sec:6.2}

Call $U$ regular if the only Hermitian solutions of
\begin{equation}\label{6.5}
 [U,H\otimes I+I\otimes K]=0
\end{equation}
are scalar pairs. This means that the identity component of the
local unitary symmetry group of $R(t,U)$ consists of the two phase
circles on $A,B$. Indeed by \eqref{6.2} every symmetry
preserves both labels, and the infinitesimal equation on $AB$ is
\eqref{6.5}. The equation on $BA$ is equivalent to it.

\begin{proposition}\label{16}
The nonregular set is a proper real algebraic subset of $U(ab)$.
For fixed scalar pure blocks, the generic real dimension modulo
product-unitary conjugation is
\begin{equation}\label{6.6}
 a^2b^2-a^2-b^2+2\quad\text{at fixed } t^2,\qquad
 a^2b^2-a^2-b^2+3\quad\text{with } t^2\text{ free}.
\end{equation}
For either row of \eqref{6.2} these are also the generic
dimensions modulo \eqref{1.2}.
\end{proposition}

\begin{proof}
On traceless Hermitian pairs \eqref{6.5} is a real linear system.
Failure of full column rank is given by the vanishing of its maximal
minors. To exhibit full rank, fix orthonormal bases $e_i,f_j$,
numbered from $1$. Put $m=a+b-1$ and list the following $m$
nonzero orthogonal vectors, with the last one denoted by $v_m$,
\begin{equation}\label{6.7}
 \begin{gathered}
 e_1\otimes f_j\quad(1\le j<b),\qquad
 e_i\otimes(f_1+\cdots+f_b)\quad(2\le i\le a),\\
 v_m=e_1\otimes f_b+\sum_{i=2}^a e_i\otimes(f_1-f_2).
 \end{gathered}
\end{equation}
Make these $m$ lines simple eigenspaces of a unitary with distinct
phases on them and one other phase on the orthogonal complement.
A commuting sum in \eqref{6.5} preserves each line. If $e\otimes f$
is an eigenvector of that sum, projecting onto $e^\perp\otimes f$
and $e\otimes f^\perp$ shows that $e,f$ are eigenvectors of $H,K$.
Thus $H$ is diagonal, and $K$ is diagonal since it preserves the
first $b-1$ basis lines and is Hermitian. The vector
$f_1+\cdots+f_b$ forces $K$ to be scalar. The nonzero component
of $v_m$ in every row now forces $H$ to be scalar. A maximal minor
nonzero at this example cannot vanish on an open set of the
connected real analytic manifold $U(ab)$.

At fixed $t$ a change of label bases sends
$U$ to $(g_A\otimes g_B)U(g_A\otimes g_B)^*$. A regular orbit
has real dimension $a^2+b^2-2$, giving the first number in
\eqref{6.6}. The independent coordinate $t^2$ adds one.
For the unequal row the spectrum of $T$ forces the overall phase
in \eqref{1.2} to be $1$ and both labels to be preserved.
For the equal row the only further possibility is phase $-1$ and
exchange of the two $k$-dimensional summands. After identifying
their bases this sends $U$ to $-F_k U^*F_k$ at fixed $t$, with
$F_k$ the flip on $\C^k\otimes\C^k$. In both rows the square of
the overall phase is one, so $\Tr R^2$ fixes $t^2$. The remaining
finite identifications preserve dimension.
\end{proof}

\subsection{Eliminating external products}\label{sec:6.3}

We use the following dimension facts for real semialgebraic sets
\cite{BCR}. Images have dimension at most that of the domain. If
every nonempty fibre has dimension at least $h$, the image has
dimension at most the dimension of the domain minus $h$. Finite
unions take the largest dimension, and closure preserves dimension.
For the spectral choices below, separate the finitely many
multiplicity patterns. Distinct eigenvalues can be ordered
lexicographically by their real and imaginary parts. Spectral
projections are then semialgebraic by interpolation.

\begin{lemma}\label{17}
Suppose $U$ is regular and $R(t,U)$ in \eqref{6.2} is
generated up to \eqref{1.2}, allowing even the enlarged rule.
There is an untwisted factor $N$ in \eqref{3.3} with exactly
two joint eigenspaces $A_0,B_0$ of $\Talg(N)$. For a space $D_0$
of dimension $c$ one has
\begin{equation}\label{6.8}
 A=A_0\otimes D_0,\qquad B=B_0\otimes D_0,\qquad
 c\mid a,\quad c\mid b .
\end{equation}
If $c=1$, then $R(t,U)=p(N)$ for a polynomial $p$. Parameters
$U$ arising with $c>1$, for any $t$, lie in a finite union of
semialgebraic sets of dimension less than $a^2 b^2$.
\end{lemma}

\begin{proof}
In the equal case $\Tr R=0$, so proposition~\ref{7} forces some
nontrivial $\Talg(N)$. In the unequal case suppose that all these
algebras are scalar. For nonreal $t$ the two mixed eigenvalues
$t,-t$ each have multiplicity $ab$ and
\[
 p_1=\frac{a^2+b^2}{(a+b)^2}
 =\frac12+\frac{(a-b)^2}{2(a+b)^2}>\frac12 .
\]
For $t=\pm1$ the eigenvalue $-1$ has multiplicity $ab$ and
$p_1=1-ab/(a+b)^2>3/4$. Both conclusions contradict
proposition~\ref{8}. The multiplicities follow from
the off-diagonal mixed restriction, whose square is $t^2 I$ and
whose trace is zero.

For coprime $a,b$ there is a shorter arithmetic check. The spectrum
is contained in $\{1,t,-t\}$ and $\Tr R=a^2+b^2$. Scalar trace
algebras would give $(a^2+b^2)^2/(a+b)\in\Z$ by
proposition~\ref{7}. Modulo $d=a+b$ the numerator equals $4a^4$.
As $\gcd(a,d)=1$, this would imply $d\mid4$, impossible for $d\ge5$.

By \eqref{2.2}, unitaries of the nontrivial $\Talg(N)$, extended
by identities on the other factors, are local symmetries of every
element of the represented two-site algebra. Their tensor squares
commute with every polynomial in $N$. This unitary group is a
connected torus. Regularity therefore places the extended algebra
inside $\C P+\C Q$, by applying the assertion to rotations of
each minimal projection. The algebra is nontrivial, so equality
holds. This proves \eqref{6.8}. When $c=1$ the remaining factors
act by scalars on two sites. In particular this conclusion always
applies whenever $\gcd(a,b)=1$.

Suppose $c>1$ and write $a=rc$, $b=sc$, where
$r=\dim A_0$ and $s=\dim B_0$. Denote the mixed maps of $N$ by
$C_0:A_0 B_0\to B_0 A_0$ and $D_1:B_0 A_0\to A_0 B_0$.
They exist by \eqref{2.3}. After shuffling the factors write
$R(t,U)=\sum_{j\ge0}N^j\otimes L_j$, a finite sum in which we
allow arbitrary matrices $L_j$ on $D_0^{\otimes2}$. Only odd
powers contribute to label exchange. The two mixed maps are
\begin{equation}\label{6.9}
 \sum_{h\ge0} C_0(D_1C_0)^h\otimes L_{2h+1},\qquad
 \sum_{h\ge0} D_1(C_0D_1)^h\otimes L_{2h+1}.
\end{equation}

For $r=s=1$ we have $a=b=k=c$. The maps in \eqref{6.9} are scalar multiples of a single matrix in common
coordinates on $D_0^{\otimes2}$. Their product is $t^2I$, so the
square of the first map is scalar. Its matrix is $t F_k U'$ with
$U'$ a product-unitary conjugate of $U$. Consequently
\begin{equation}\label{6.10}
 F_k U' F_k=\eta (U')^{-1}\qquad(\eta\in\mathbb T).
\end{equation}
In particular the eigenvalue multiset of $U$ is invariant under
$z\mapsto\eta/z$. For each matching permutation $\pi$ the
relations $z_i z_{\pi(i)}=z_1 z_{\pi(1)}$ include a nontrivial
equation on the phase torus, since $k^2\ge4$ leaves an index outside
$\{1,\pi(1)\}$. The eigenvalues supply at most $k^2-1$ parameters.
An ordered orthogonal decomposition into lines contributes at
most $\dim U(k^2)-k^2=k^4-k^2$.

For $rs\ge2$ let $D_1 C_0=\sum_\nu\nu E_\nu$ be the spectral
decomposition. The first map in \eqref{6.9} becomes
\begin{equation}\label{6.11}
 \sum_\nu C_0 E_\nu\otimes K_\nu,\qquad
 K_\nu=\sum_{h\ge0}\nu^h L_{2h+1}.
\end{equation}
It is unitary. Multiplication by its adjoint on the left gives
$\sum_\nu E_\nu\otimes K_\nu^*K_\nu=I$, hence all $K_\nu$ are
unitary. Absorb $t^{-1}$ into each $K_\nu$ to count the maps
$F_{AB}U$ simultaneously for all $t$. Allow two arbitrary
unitaries $C_0,D_1$ of size $rs$, at most $rs$ unitaries
of size $c^2$ and two identifications of the one-site spaces
in \eqref{6.8}. The total is bounded by
\begin{equation}\label{6.12}
 2r^2s^2+rsc^4+a^2+b^2 < a^2b^2 .
\end{equation}
Indeed $r\ge1$, $s\ge2$ and $c\ge2$. Dividing the left side by
$a^2b^2$ gives
\[
 \frac{2}{c^4}+\frac{1}{rs}+
 \frac{1}{c^2}\left(\frac{1}{r^2}+\frac{1}{s^2}\right)
 \le \frac18+\frac12+\frac5{16}=\frac{15}{16}.
\]
There are only finitely many possible common divisors $c$.
\end{proof}

\section{Polynomial preimages and the dimension of the exception}\label{sec:7}

Suppose $R=R(t,U)=p(N)$ for one of the three untwisted sources.
By \eqref{6.2}, $P$ and $Q$ are spectral projections of
$\Tr_2 p(N)$ even if the pure and mixed eigenvalues of $R$ coincide.
Proposition~\ref{1} implies that $N$ exchanges the labels. In
particular $F N$ commutes with $P\otimes I$ and $I\otimes P$
separately. This observation will let us work directly on the mixed
space at the involutive parameters.

A direct sum $N$ forces $U$ to be scalar, without any regularity
assumption. Indeed its summand projection commutes with $P,Q$ since
its phase rotations are local symmetries of $R$. On pairs in opposite
summands, $N^2$ is a fixed scalar even under the enlarged rule.
There $p(N)=xI+yN$ with the same $x,y$ throughout. If the sum
splits $A$, take two nonzero vectors in $A$ from opposite summands.
The prescribed scalar action on this pair forces $y=0$. A nonzero
vector in $B$ from one summand can then be paired with a vector in
$A$ from the other, contradicting strict exchange. The same reasoning
applies to $B$. The only possible splitting is $A\oplus B$, and
the mixed maps are scalar flips.

\subsection{Finding a monomial basis adapted to the labels}\label{sec:7.1}

The pure spaces need not be spectral subspaces of $R$. In particular
at $t=\ii$ in the equal row its spectrum consists only of $\ii,-\ii$.
The following argument uses the entries of the one-site projection
$P$ in a monomial basis of the unknown preimage.

\begin{lemma}\label{18}
Suppose $N$ is monomial and $R(t,U)=p(N)$ in \eqref{6.2}.
There is an orthonormal basis of $V$ adapted to $A,B$ in which $N$
is still monomial under either of the following conditions.
\begin{enumerate}
\item The matrix $U$ is regular and either $\gcd(a,b)=1$ or
$a=b$ is prime.
\item We have $a=b=2$ and for Hermitian $H,K$ each of
$[U,H\otimes I]=0$ and $[U,I\otimes K]=0$ forces the corresponding
matrix $H$ or $K$ to be scalar.
\end{enumerate}
\end{lemma}

\begin{proof}
Start in an orthonormal monomial basis $(x_i)$ for $N$ and write
$W=FN$. Join distinct indices $i,i'$ when $P_{ii'}\ne0$.
For a connected component $X$ put $V_X=\operatorname{span}\{x_i:i\in X\}$,
$s_X=|X|$ and $r_X=\operatorname{rank}(P|_{V_X})$.
These restrictions exist since $P$ is block diagonal by components.

The permutation of the monomial matrix $W$ preserves two edge
relations on ordered pairs. One changes only the first index along
an edge and the other changes only the second. Indeed these are the
off-diagonal supports of $P\otimes I$ and $I\otimes P$, which commute
with $W$. Monomial conjugation only permutes the support and multiplies
entries by nonzero phases. The inverse has the same property. Thus
a rectangle $X\times Y$ maps onto a rectangle $X'\times Y'$.
Along a path in $Y$ the first output index is fixed, and along a
path in $X$ the second output index is fixed. On this rectangle
the permutation is therefore a product of bijections. Restricting
$P\otimes I$ to $V_X\otimes x_j$ for one $j\in Y$ and transporting
by $W$ gives $s_X=s_{X'}$ and $r_X=r_{X'}$. The second leg gives
the corresponding equalities for $Y,Y'$.

In particular the projection onto the sum of components of a given
type $(s_X,r_X)$ commutes with $W$ in each leg. Its phase rotations
are local symmetries of $N$ and $p(N)$. Under regularity the
projection belongs to $\C P+\C Q$. If every component is pure,
the original basis is adapted. If a component meets both labels,
the projection for its type can only be $I$. All components then
have this type. Their number divides both $a$ and $b$. Under the
first hypothesis this leaves one connected component, or $a=b$
components of size two and rank one.

Under the second hypothesis we can also reduce to a connected graph
or to components of size at most two. The only other partition of
four is $3+1$. Its singleton projection commutes with $W$ on each
leg by the size property. The singleton lies entirely in one label,
so its rotations give a forbidden one-sided symmetry of $U$.

For components of size at most two, any connected two-point component
has rank one, as ranks zero and two would give no edge. Diagonalize
$P$ in each component. In a rectangle the nonzero joint eigenspaces
of $P\otimes I,I\otimes P$ are now product lines. The unitary $W$
takes them to the corresponding lines in the target rectangle.
This gives the required basis for $N=FW$.

If the graph is connected, write
\[
 W(x_i\otimes x_j)=c_{ij}\,x_{\sigma(i)}\otimes x_{\tau(j)} .
\]
For an edge $i,i'$ the identity
$P_{ii'}=\bar c_{ij}c_{i'j}P_{\sigma(i)\sigma(i')}$
forces $\bar c_{ij}c_{i'j}$ to be independent of $j$.
Following a path from a fixed index gives $c_{ij}=u_i v_j$.
Thus $W=G\otimes H_0$ for unitaries commuting with $P$.
Substitution of $N(x\otimes y)=H_0y\otimes Gx$ into the braid
relation yields $G H_0=H_0 G$ on the middle leg.
Simultaneous diagonalization of $P,G,H_0$ finishes the proof.
\end{proof}

We record two consequences for a monomial preimage in an adapted
basis. The mixed space is a union of permutation cycles of $N$.
On each cycle of length $j\le2ab$, diagonal rephasing of the
two-site coordinates makes $N$ a scalar times a cyclic shift.
Indeed choose a $j$-th root of the product of the cycle phases and
absorb their successive ratios to that root into the basis vectors.
The operator
\[
 H_{\rm mix}=t^{-1}R(t,U)|_{AB\oplus BA}
\]
is a polynomial in this restriction and squares to the identity.
It is diagonal in the corresponding Fourier basis with signs as
entries. There are only finitely many cycle patterns and choices
of signs. Diagonal conjugation costs at most $2ab-1$ parameters,
since the common phase acts trivially. Identifying the two one-site
bases with the prescribed labels costs at most $a^2+b^2-2$ more,
since both scalar circles act trivially. The forward block of
$H_{\rm mix}$ recovers $U$. Thus, simultaneously for all $t$,
the dimension is bounded by
\begin{equation}\label{7.1}
 (2ab-1)+(a^2+b^2-2)=(a+b)^2-3 .
\end{equation}
The two-site rephasing is used only for the count.

\begin{lemma}\label{19}
If there is a monomial preimage in an adapted basis and
$\|U-I\|_{\rm op}<1/(ab)$, then $U$ is diagonal in a product
basis of $AB$.
\end{lemma}

\begin{proof}
Up to phases the matrix entries in one cycle have the form
\[
 b_m=\frac1j\sum_{h=0}^{j-1}\epsilon_h e^{2\pi\ii hm/j},
 \qquad \epsilon_h\in\{1,-1\}.
\]
When $m\ne-m\bmod j$, the identities $b_{-m}=\bar b_m$ and
$\sum_m |b_m|^2=1$ imply $|b_m|\le1/\sqrt2$. Otherwise the
summands are signs, so $|b_m|=1$ or $|b_m|\le1-2/j$.
As $ab\ge4$ and $j\le2ab$, an entry of modulus greater than
$1-1/(ab)$ must have modulus one. Now
\[
 \|H_{\rm mix}-F|_{AB\oplus BA}\|_{\rm op}
 =\|U-I\|_{\rm op}<1/(ab).
\]
Every flipped entry therefore has modulus one. Unitarity makes
all other entries in those columns zero. Removing the flip gives
the claimed product diagonalization.
\end{proof}

\subsection{Degree spaces of a group-type preimage}\label{sec:7.2}

In \eqref{3.1} unitarity makes each $g_j$ unitary and forces
$g_i=g_j$ if $\langle x_i,x_j\rangle\ne0$. This follows by
comparing the inner products of $x_i\otimes y$ and $x_j\otimes z$
before and after applying $N$. Group the basis vectors of equal
degree into orthogonal spaces $V_g$ with projections $E_g$.
Then
\begin{equation}\label{7.2}
 FN=\sum_g E_g\otimes g,\qquad g V_h=V_{ghg^{-1}} .
\end{equation}
To see the second identity, apply the braid relation to
$x\otimes y\otimes z$ with $x\in V_g$, $y\in V_h$.
If the component of $gy$ in $V_s$ is nonzero, comparison on
that component for all $z$ gives $sg=gh$. Conjugation is
injective on the finite degree set, hence permutes it. Invertibility
then gives equality of the indicated spaces.

Since $FN$ commutes with $P$ on both sites, each $g$ preserves
$A,B$ and $P$ preserves every $V_g$. For the latter assertion
compress the first-leg commutator between $E_g$ and $E_h$ to obtain
$E_g P E_h\otimes(h-g)=0$ for distinct degrees. Write
$A_g=A\cap V_g$ and $B_h=B\cap V_h$.

In dimension four every group-type operator is monomial. If all
degree spaces are lines this follows from \eqref{7.2}.
For the partitions $4$, $3+1$ and $2+2$ each degree fixes
itself under conjugation, hence also every other degree.
For $2+1+1$ each singleton degree fixes itself and the unique
double degree, hence also the remaining singleton. Both singleton
degrees therefore commute with the double degree. In all cases
with a larger degree space the degree matrices commute and
preserve each space. Diagonalizing them simultaneously within
each space gives a monomial basis.

\begin{lemma}\label{20}
If $U$ is regular and $\|U-I\|_{\rm op}<1$, a group-type
polynomial preimage is impossible.
\end{lemma}

\begin{proof}
For unit vectors $x\in A_g$, $y\in B_h$ one has
\[
 |\langle y\otimes x,R(t,U)(x\otimes y)\rangle|
 =|\langle x\otimes y,U(x\otimes y)\rangle|>0 .
\]
The ordered product of two degrees is preserved by $N$, since the
pair $(g,h)$ moves to $(ghg^{-1},g)$. Distinct product labels give
orthogonal sums of degree spaces. Every polynomial in $N$ preserves
them as well. The displayed coefficient therefore forces $gh=hg$
for every pair with $A_g,B_h$ nonzero.

It follows that $N$ interchanges $A_g B_h$ and $B_h A_g$ for
each such pair. The strictly exchanging polynomial $R(t,U)$ maps
the first into the second, so $U$ preserves every $A_g B_h$.
Projections onto the individual $A_g$ or $B_h$ now give one-sided
solutions of \eqref{6.5}. Regularity leaves one degree in $A$
and one in $B$. On the mixed space $N$ is then a flip with
the two unitaries $g|_B$ and $h|_A$ acting in the respective
directions. Diagonalize these in $B$ and $A$. The span of each
product vector and its flip is invariant under $N$, hence under
$p(N)$. Strict exchange makes $U$ diagonal in this product basis.
A nonscalar diagonal $H$ would solve \eqref{6.5} with $K=0$,
a contradiction.
\end{proof}

\subsection{A uniform exceptional set}\label{sec:7.3}

\begin{theorem}\label{21}
For either choice in \eqref{6.2} there is a closed
semialgebraic set $\mathcal E_{a,b}\subset U(ab)$ of real
dimension less than $a^2 b^2$ such that for every
$U\notin\mathcal E_{a,b}$ and every $t\in\mathbb T$ the operator
$R(t,U)$ is outside the generated class up to \eqref{1.2}.
This holds even for the enlarged rule of theorem~\ref{12}.
The complement is open, dense and of full Haar measure. It gives
the generic dimensions \eqref{6.6} of local counterexample
classes, including the fixed-phase dimension for \eqref{6.4}.
\end{theorem}

\begin{proof}
Discard the nonregular set and the lower-dimensional sets of
lemma~\ref{17}. We are reduced to $R(t,U)=p(N)$.
For fixed $N$ and $t$ the polynomial has only finitely many
possible images, since it assigns values in
$\{\alpha_0,\beta_0,t,-t\}$ to the distinct eigenspaces of $N$.
This also covers all coincidences among these values. A direct
sum forces scalar $U$, as proved above.

For a monomial $N$ with $a=b=2$, lemma~\ref{18}
and \eqref{7.1} give $13<16$. For $d\ge5$ we give a bound
valid whether or not an adapted monomial basis has been found.
Fix a permutation pattern in a model one-site basis. Allow
$d^2$ phase parameters for the monomial entries of $N$ and
one parameter $t$. For each spectral assignment the two
eigenspaces of $\Tr_2 p(N)$ specify the label spaces in the
model. If their dimensions or eigenvalues are wrong there is
no contribution. Otherwise a unitary $J$ identifying those spaces
with $A,B$ adds $a^2+b^2$ parameters.

Each nonempty fibre over $U$ has dimension at least $d+1$.
For any diagonal one-site unitary $D$ and $z\in\mathbb T$ use
\[
 N\longmapsto z(D\otimes D)N(D\otimes D)^*,\qquad
 J\longmapsto JD^*,\qquad p(X)\longmapsto p(z^{-1}X).
\]
The permutation and the final operator are unchanged. Given the
initial tuple, the new $J$ recovers $D$, then the new $N$ recovers
$z$. The change in $p$ merely transports the finite spectral
assignment. We count the union of those assignments, so any
reordering of spectral values is harmless. The image has dimension
at most
\begin{equation}\label{7.3}
 d^2+a^2+b^2-d<a^2 b^2 .
\end{equation}
For fixed $b\ge3$ the difference between right and left increases
for $2\le a\le b$. At $a=2$ it is $2b^2-3b-6>0$.

For group type the case $d=4$ reduces to the monomial case by
section~\ref{sec:7.2}. Suppose $d\ge5$. The group generated
by the degrees acts transitively on the nonzero $A_g$. Otherwise
the projection onto one proper orbit in $A$ would commute with all
$E_g$ and all $g$. Its phase rotations would be additional connected
local symmetries of $N$ and of $R(t,U)$. This contradicts regularity.
The same applies to $B$. Write $\ell$ and $j$ for the common
dimensions within the two labels. There are at most $a/\ell+b/j$
degrees, since a degree may occur on both sides.

The choices of the two orthogonal decompositions have dimension
$a^2-a\ell+b^2-bj$. For example the stabilizer of the ordered
decomposition of $A$ is $U(\ell)^{a/\ell}$. Each $g$ permutes these
blocks within the two labels, with at most $a\ell+bj$ real
parameters for its block unitaries. All permutations and matchings
are finite choices. Multiplying every $g$ by the same phase just
scales $N$ and can be absorbed in the spectral assignment. This
free circle cancels the one parameter $t$. Thus the bound is
\begin{equation}\label{7.4}
 D_{\ell j}=a^2+b^2+(a/\ell+b/j-1)(a\ell+bj) .
\end{equation}
When $a\ge3$, the ratio $j/\ell$ lies between $1/b$ and $b$,
so $D_{\ell j}\le 2a^2+2b^2+ab(b+1/b)<a^2b^2$.
Indeed the last difference is
$(a^2-a-2)b^2-2a^2-a\ge 2a^2-a>0$.
For $a=2$ one obtains
\[
 D_{1j}=6+2b^2+b(j+2/j)\le 3b^2+8,\qquad
 D_{2j}=4+2b^2+4b/j\le2b^2+4b+4.
\]
The first bound uses the maximum of $j+2/j$ at an endpoint of
$[1,b]$. Both bounds are strictly below $4b^2$ for $b\ge3$.

All spaces used for the bounds are semialgebraic, allowing the
finite spectral choices described before lemma~\ref{17}. In
particular we have bounded the projection to $U$ of the whole
parameter set including $t$, with no degree bound on $p$ needed.
Take the closure of the finite union of the indicated images and
discarded sets. The dimension is still strictly below $a^2 b^2$.
A lower-dimensional semialgebraic set has zero volume in this
compact Lie group, hence zero Haar measure. On its open complement
the local orbit dimensions are those in proposition~\ref{16}.
\end{proof}

For $a=2$, $b=3$ the arithmetic obstruction is $169/5$.
In $U(6)$, of dimension $36$, the monomial bound \eqref{7.3}
is $33$. The adapted basis in lemma~\ref{18} improves this
to $22$ by \eqref{7.1}. For $(\ell,j)=(1,1),(1,3),(2,1),(2,3)$
the group bounds are $33,35,34,26$. The regular local orbit
dimension is $11$, leaving $25$ parameters at fixed phase.
For $a=3$, $b=6$ the two values of $p_1$ used in
lemma~\ref{17} are $5/9$ and $7/9$. The only possible common
factor of size greater than one is $c=3$, with $r=1$ and $s=2$.
The bound \eqref{6.12} then gives $8+162+45=215<324$.
In the equal row the fixed-phase and free-phase dimensions are
$k^4-2k^2+2$ and $k^4-2k^2+3$. For comparison, the dimensions in several small cases are
\[
 \begin{array}{c|c|r|rr}
 d &(a,b)&\dim_{\R}U(ab)&\text{fixed }t^2&\text{free }t^2\\ \hline
 4&(2,2)&16&10&11\\
 5&(2,3)&36&25&26\\
 6&(3,3)&81&65&66\\
 8&(4,4)&256&226&227\\
 10&(5,5)&625&577&578
 \end{array}
\]
The last two columns count local classes. The full-measure
assertion concerns the indicated parameter groups, with no
measure on the space of all braid operators assumed.

\begin{corollary}\label{22}
For each $t$ the full representation class of $R(t,I)$ in
theorem~\ref{15} has an open dense subset of full smooth
volume outside the generated class up to \eqref{1.2}. The same
holds on each involutive component there, even under the enlarged
rule.
\end{corollary}

\begin{proof}
Put $K=\{g_A\otimes g_B\}$ for the product unitary group. Replace
$\mathcal E_{a,b}$ by the subset
\[
 \{U\mid gUg^*\in\mathcal E_{a,b}\ \text{for every }g\in K\}.
\]
This is closed, invariant under $K$ and still lower-dimensional.
It is semialgebraic since its complement is the projection of the
semialgebraic set of pairs with $gUg^*\notin\mathcal E_{a,b}$.
It still contains every generated parameter, because generation
up to \eqref{1.2} is unchanged by the whole group $K$.
It therefore defines a closed subset in the bundle of
theorem~\ref{15}. In every local frame it is a product
with a lower-dimensional fibre, hence has empty interior and zero
volume for any smooth positive density. The phase change in
\eqref{6.4} preserves the assertion.
\end{proof}

\section{Explicit involutions and the least possible dimension}\label{sec:8}

The dimension estimates leave open how to select an individual
parameter. We give two constructions, first using orthogonal
projections over $\Q(\ii)$ and then using a real skew-symmetric
matrix over $\Q$. Both arguments use the lemmas about matrices
close to the identity and do not require finding the exceptional set.

\subsection{A construction with rational projections}\label{sec:8.1}

For the explicit examples choose coprime $a,b$ in the unequal row
of \eqref{6.2}, or take its equal row with $k$ prime. Let $v_1,\ldots,v_m$ be the vectors of \eqref{6.7}
in the order displayed, with $m=a+b-1$, and put
$\Pi_j=v_jv_j^*/\langle v_j,v_j\rangle$. Define
\begin{equation}\label{8.1}
 U(z)=I+\sum_{j=1}^{m-1}(z^j-1)\Pi_j+(z^{2m}-1)\Pi_m,
 \qquad z=e^{\ii\theta},\quad 0<\theta<\frac{1}{2mab}.
\end{equation}

\begin{theorem}\label{23}
Every $R(t,U(z))$ in \eqref{8.1} is outside the generated
class up to \eqref{1.2}, even with two independent flip phases.
For fixed $t$ these operators are pairwise locally inequivalent and
converge to $R(t,I)$ as $\theta$ tends to zero. In particular in
every dimension $d\ge4$ one can take the involution \eqref{6.4}
with
\begin{equation}\label{8.2}
 z=\frac{4mab+\ii}{4mab-\ii}
\end{equation}
and the dimensions in the following table. Its entries belong to
$\Q(\ii)$ in the displayed bases.
\begin{equation}\label{8.3}
 \begin{array}{c|c}
 d & (a,b)\\ \hline
 4,\ 6 &(d/2,d/2)\\
 2k+1\ge5 &(k,k+1)\\
 2k\ge8,\ k\ \text{even}&(k-1,k+1)\\
 2k\ge10,\ k\ \text{odd}&(k-2,k+2)
 \end{array}
\end{equation}
\end{theorem}

\begin{proof}
The projections are mutually orthogonal. The exponents
$0,1,\ldots,m-1,2m$ yield distinct phases on the stated interval.
The exponent zero occurs on a complement of dimension
$ab-m=(a-1)(b-1)\ge1$. The proof of proposition~\ref{16}
therefore proves regularity for this particular unitary. Furthermore
\[
 \|U(z)-I\|_{\rm op}
 \le 2m\theta <1/(ab).
\]

Suppose a presentation exists and apply lemma~\ref{17}. In
the coprime case $c=1$. In the equal prime case $c>1$ would imply
$r=1$ in \eqref{6.9}. Equation \eqref{6.10} would pair the
eigenvalues with a common product. All sums of two exponents lie
between $0$ and $4m$ and $4m\theta<2\pi$, so equal phase products
require equal integer sums. The smallest and largest exponents
force this common sum to be $2m$. The exponent $1$ would then
require the absent exponent $2m-1$. Hence $c=1$ in this case too.

We now have $R(t,U(z))=p(N)$. The direct-sum case forces a scalar
$U(z)$. For a monomial preimage, lemma~\ref{18} gives an
adapted basis and lemma~\ref{19} gives a product diagonal
$U(z)$. Both contradict regularity, since a nonscalar diagonal $H$
with $K=0$ then satisfies \eqref{6.5}. Lemma~\ref{20}
excludes the group-type case. This proves the exclusion for all $t$.

The real part of the trace of $U(z)$ equals
\[
 ab-m+\sum_{j=1}^{m-1}\cos(j\theta)+\cos(2m\theta).
\]
It is positive and strictly decreasing on the specified interval.
In the unequal case $\Tr U$ is invariant under the allowed product
conjugations. In the equal case $|\Tr(FR)|=2|\operatorname{Re}\Tr U|$
by \eqref{6.3}, even with exchange of the labels. This separates
the local classes. The limit follows directly from \eqref{8.1}.

In \eqref{8.3} the two equal sizes are prime. In the odd
row the sizes are consecutive. In the last two rows both are odd
and their difference is $2$ or $4$, so their greatest common
divisor is one. Finally \eqref{8.2} has argument
$2\arctan(1/(4mab))<1/(2mab)$. All entries of the projections
$\Pi_j$ are rational since the vectors in \eqref{6.7} have
integer coordinates. This proves the field assertion.
\end{proof}

For example $d=5$ gives $(a,b)=(2,3)$, $m=4$ and $z=(96+\ii)/(96-\ii)$.
In $AB$ the four simple eigenlines are spanned by
\[
 e_1\otimes f_1,\quad e_1\otimes f_2,\quad
 e_2\otimes(f_1+f_2+f_3),\quad
 e_1\otimes f_3+e_2\otimes(f_1-f_2).
\]
Give these lines eigenvalues $z,z^2,z^3,z^8$ and their common
orthogonal complement eigenvalue $1$. With the identity on both
pure spaces this gives a $25\times25$ involution. Its trace is
$13$, its partial trace is $2I_A\oplus3I_B$, and its $45$
nonzero entries are tabulated in the supplementary material.

\subsection{Real rational matrices}\label{sec:8.2}

The projection construction distinguishes a spectrum from its
reciprocal. For a real orthogonal matrix the eigenvalues are already
closed under inversion. We use the two partial traces of a
skew-symmetric matrix to distinguish the two tensor factors instead.

Let $D_n=\operatorname{diag}(0,1,\ldots,n-1)$, and let $J_n$ be the
real matrix with $1$ on the first superdiagonal, $-1$ on the first
subdiagonal and zero elsewhere. On $AB$ define
\begin{equation}\label{8.4}
 X=2J_a\otimes D_b+D_a\otimes J_b,\qquad
 U_s=(I+sX)(I-sX)^{-1}.
\end{equation}

\begin{theorem}\label{24}
Take $a,b$ from \eqref{8.3} and $0<2s\|X\|_{\rm op}<1/(ab)$.
For every $t\in\mathbb T$ the matrix $R(t,U_s)$ is outside the
generated class, even with independent flip phases and complex local
unitaries. At fixed $t$ distinct $s$ in this interval give distinct
local classes. In particular every $d\ge4$ admits real symmetric
orthogonal counterexamples $S_{U_s}$ over $\Q$. One may take
\begin{equation}\label{8.5}
 s=\frac{1}{8ab(a+2b)} .
\end{equation}
The exclusion holds throughout a neighbourhood of $U_s$ in
$SO(ab)$, simultaneously for all $t$.
\end{theorem}

\begin{proof}
The matrix $X$ is nonzero and $X^{\rm T}=-X$. Its Cayley transform
$U_s$ is real orthogonal, with determinant one by continuity from
$s=0$. The singular values of $I-sX$ are at least one, so
\[
 \|U_s-I\|_{\rm op}=\|2sX(I-sX)^{-1}\|_{\rm op}
 \le 2s\|X\|_{\rm op}<1/(ab).
\]
As $\|J_n\|_{\rm op}\le2$ by the two shifts defining it, we have
$\|X\|_{\rm op}\le 4(b-1)+2(a-1)$. This gives the required
inequality for \eqref{8.5}.

To verify regularity, take Hermitian $H,K$ as in \eqref{6.5}.
Commuting with $U_s$ is equivalent to commuting with $X$, since
$sX=(U_s-I)(U_s+I)^{-1}$. Taking the two partial traces of the
commutator with $X$ gives
\[
 2(\Tr D_b)[J_a,H]=0,\qquad (\Tr D_a)[J_b,K]=0 .
\]
Here the trace of each $J_n$ vanishes and both diagonal traces are
positive. The remaining commutator equation is
\[
 2J_a\otimes[D_b,K]+[D_a,H]\otimes J_b=0 .
\]
Contract the first leg against $J_a$ in the Hilbert--Schmidt inner
product. Since $[J_a^*,H]=0$, cyclicity gives
$\Tr(J_a^*[D_a,H])=0$. Thus $[D_b,K]=0$, and then $[D_a,H]=0$.
The simple diagonal spectra force $H,K$ to be diagonal. Commuting
with the respective $J_n$ equates consecutive diagonal entries.
This proves regularity over the complex numbers.

Apply lemma~\ref{17}. For coprime $a,b$ we have $c=1$.
If $a=b=k$ is prime and $c>1$, equation \eqref{6.10} gives
$F_k U' F_k=\eta(U')^{-1}$ with $U'$ a product-unitary conjugate
of $U_s$. The trace of $U_s$ is positive and real, by the norm
bound and reality. Taking traces forces $\eta=1$. Under the inverse
Cayley transform this equality becomes $F_k X' F_k=-X'$, with the
same product change of basis on $X$. This would give equal
Hilbert--Schmidt norms for the partial traces of $X$, because a
product change of basis conjugates each partial trace separately.
But
\[
 \Tr_1 X=(\Tr D_k)J_k,\qquad \Tr_2 X=2(\Tr D_k)J_k .
\]
Hence $c=1$ in the equal case as well.

The resulting polynomial preimage cannot be a direct sum, since
$U_s$ is regular. Lemmas~\ref{18} and~\ref{19} would
make $U_s$ product diagonal in the monomial case, contrary to
regularity. Lemma~\ref{20} excludes group type.
The norm bound and regularity are open conditions. Within $SO(ab)$
the inverse Cayley transform is continuous near $U_s$, and the
inequality of partial trace norms persists there. This proves the
neighbourhood assertion.

If the eigenvalues of $X$ are $\ii x_j$ with $x_j\in\R$, then
\[
 \Tr U_s=\sum_j\frac{1-s^2x_j^2}{1+s^2x_j^2}.
\]
This is strictly decreasing because some $x_j$ is nonzero.
As in theorem~\ref{23}, use $\Tr U_s$ in the unequal row
and $|\Tr(FR)|$ in the equal row to separate local classes.
For rational $s$, inversion of $I-sX$ uses only rational
operations. Both mixed maps of $S_{U_s}$ are real rational and its
pure blocks are signed identities.
\end{proof}

In dimension four one can take $s=1/19$. Here
$\|X\|_{\rm op}=\sqrt5$, as $X$ maps the last basis vector to
$(0,2,1,0)^{\rm T}$, maps that vector back to $-5$ times the
last basis vector and vanishes on their orthogonal complement.
In the lexicographic basis of $AB$ this gives
\begin{equation}\label{8.6}
 U_{1/19}=\frac{1}{183}
 \begin{pmatrix}
 183&0&0&0\\
 0&179&-2&38\\
 0&-2&182&19\\
 0&-38&-19&178
 \end{pmatrix}.
\end{equation}
Use $I,-I$ on $AA,BB$ and $F_{AB}U_{1/19}$ and its transpose
on the mixed spaces. These four blocks specify a $16\times16$
symmetric orthogonal counterexample with $28$ nonzero entries.
The supplementary material lists its entries and those for
$d=5$ with $s=1/384$.

\begin{corollary}\label{25}
The original rules generate every local class exactly in dimensions
$d=1,2$. Thus \eqref{1.3} holds. A real orthogonal counterexample
with finite braid images exists in every $d\ge3$.
For each $d\ge4$ there are continuous
families of pairwise locally inequivalent self-adjoint involutions
outside the generated class, including real families with dense
rational points. At all braid levels their
representations are unitarily equivalent to those of a generated
involution. These exclusions persist under the enlarged rule.
\end{corollary}

\begin{proof}
For $d=1$ all solutions are scalar. In dimension two use the
unitary local normal forms of \cite{Dye,CL,Lec}. Three families
are monomial. The remaining representative, up to phase, is
$(I+\ii Z\otimes Y)/\sqrt2$ with the Pauli conventions of
section~\ref{sec:5}. It has a twisted presentation on $\Z/2$.
The adjacent copies of $Z\otimes Y$ are involutions and
anticommute, and the distant copies commute. Thus they realize
\eqref{3.2} for $\nu=1$ and $\tau(1,1)=-1$, and the same
braid computation as for \eqref{5.1} holds in the abstract
tower. This proves the positive assertion.

For $d=3$ take $R_{1,1,1}$ from theorem~\ref{12}. In the inverse
of the plane basis change of corollary~\ref{14},
$X,Y,Z$ go to $Z,X,Y$ respectively. The plane block becomes
$(I+\ii Z\otimes Y)/\sqrt2$, and the two mixed maps become $X$.
All entries now lie in $\Q(\sqrt2)$. The image is finite at every
level by corollary~\ref{13}. Within these two tori one
cannot obtain rational entries even after local equivalence,
because the invariant $|\Tr R|^2=9+4\sqrt2$ is irrational.

For $d\ge4$ use \eqref{8.3}, theorem~\ref{24} and
\eqref{6.4}. The positive rational numbers are dense in the
interval of admissible $s$. Lemma~\ref{10} intertwines these
representations with those of $S_I$. For the full-measure
families of theorem~\ref{21} one may instead use $(k,k)$ for
every even dimension $2k$ and $(k,k+1)$ for every odd
dimension $2k+1\ge5$.
\end{proof}

\subsection{Why involutive counterexamples start in dimension four}\label{sec:8.3}

For involutions, the classification of symmetric-group characters
in \cite{LPW} identifies the representation class. We need a
single orthonormal basis of the site for the matrix itself.
In particular, equivalence to the flip at all levels does not
by itself supply such a basis.

\begin{theorem}\label{26}
Every unitary involutive braid operator in local dimension at most
three is monomial in an orthonormal site basis. In particular
the least local dimension of an involutive counterexample is four.

More precisely, in dimension three all such operators with $T=I$
have the following form in some common site basis. Take a permutation
$\pi$ of $\{1,2,3\}$ and phases $q_{ij}$ with $q_{ii}=1$ and
$q_{ji}=\bar q_{ij}$. Put $h=q_{12}q_{23}q_{31}$. Then
\begin{equation}\label{8.7}
 R(e_i\otimes e_{\pi(j)})=q_{ij}\,e_j\otimes e_{\pi(i)},
 \qquad h^{\operatorname{sgn}(\pi)}=h .
\end{equation}
Conversely every choice as above gives such an operator.
The case $T=-I$ follows by negation.
\end{theorem}

\begin{proof}
There is nothing to prove in dimension one.
The spectral spaces of the self-adjoint $T$ are exchanged by
proposition~\ref{1}. If they are all lines, unit vectors in them
give a monomial basis. In dimension three the remaining nonscalar
case is a plane $W$ and a line $L$. Identify the mixed spaces
with $W$ using a unit vector in $L$. The two maps are a unitary
$C$ and its adjoint. For $N=R|_{WW}$ the braid relation on $WWL$
gives $[N,C\otimes C]=0$. The pure partial trace is
$\Tr_2 N=r I_W$, since mixed maps have zero partial trace.
The same problem covers dimension two with scalar partial trace
by taking $W=V$ and $C=I$.

Here $2r=\Tr N$ is the difference of the sign multiplicities
in dimension four and $r\ne0$ by theorem~\ref{2}. If $|r|=2$
then $N=\pm I$ and we diagonalize $C$. For $|r|=1$ write
\[
 N=r(I-2vv^*),\qquad
 v=2^{-1/2}\sum_{i,j=1}^2 D_{ij}\,e_i\otimes e_j .
\]
Taking the partial trace gives $DD^*=I$. Invariance of the line
of $v$ gives $CDC^{\rm T}=\eta D$ for a phase $\eta$. In an
eigenbasis of a nonscalar $C$ with eigenvalues $u,w$, the
off-diagonal positions have multiplier $uw$ and the diagonal
ones have multipliers $u^2,w^2$. Since $uw$ differs from
both squares, $D$ is diagonal or antidiagonal.

For scalar $C$ a unitary congruence always makes $D$ antidiagonal.
Indeed a binary homogeneous quadratic over $\C$ has a nontrivial
zero. Normalize a row $x$ with $xDx^{\rm T}=0$ and complete it
to a unitary $S$. The unitary $SDS^{\rm T}$ has a zero in the
first diagonal position and hence also in the second. In each
case $v$ now has two nonzero entries of equal modulus. Its
reflection exchanges the corresponding two product lines with
phases and fixes the other two. This settles these cases, including
the mixed maps since $C$ is diagonal in the chosen basis.

Suppose now $d=3$ and $T=rI$. Then $3r=\Tr R$ is an odd integer
of modulus at most nine. By lemma~\ref{3},
$(3r)^2/3=\Tr(R_1R_2)$ is an algebraic integer since $(R_1R_2)^3=I$.
It is rational, hence $3$ divides $3r$. This leaves $r=\pm3,\pm1$.
The first two values give scalar operators. After negating $R$
if needed, we are reduced to $T=I$.

Put $P=(I-R)/2$ and $W=\operatorname{im}P$. This is a rank-three
projection with both partial traces $I$. On three sites the
projection onto the sign representation is
\begin{equation}\label{8.8}
 E=\frac16(I-R_1-R_2+R_1R_2+R_2R_1-R_1R_2R_1).
\end{equation}
It has trace $(27-3\cdot9+2\cdot3)/6=1$, using
\eqref{2.7} for the three-cycles. Write $E=ww^*$
for a unit vector $w$. Expanding $P_1P_2P_1$ gives
\begin{equation}\label{8.9}
 P_1P_2P_1=\tfrac14P_1+\tfrac34 E,\qquad
 P_2P_1P_2=\tfrac14P_2+\tfrac34 E .
\end{equation}
Trace over the third site in the first identity. On the left
one obtains $P^2=P$, while the first term on the right gives
$3P/4$. The other identity works from the opposite end. Thus
\begin{equation}\label{8.10}
 \Tr_3 E=P/3,\qquad \Tr_1 E=P/3 .
\end{equation}
In particular all three one-site reductions of $E$ are $I/3$.

Identify a tensor $\sum B_{jk} e_j\otimes e_k$ with the coefficient
matrix $B$. Contract $\sqrt6\,w$ on its first leg with a unit
vector $x$ and call the resulting matrix $B$. By
\eqref{8.10} these slices run through all of $W$
of Hilbert--Schmidt norm $\sqrt2$. Indeed $\Tr_1 E=P/3$ puts every such slice
in $W$ and the reduction onto site one is $I/3$. The antilinear
slice map is therefore a scaled isometry onto this three-dimensional
space. Using $\Tr_3 E=P/3$ gives
\[
 (\langle x|\otimes I)P(|x\rangle\otimes I)=BB^*/2 .
\]
For $\xi=x\otimes B/\sqrt2$, interpreting $B$ as a tensor,
we have $P_2\xi=\xi$ and $|\langle w,\xi\rangle|^2=1/3$.
Hence $\langle \xi,P_1\xi\rangle=1/2$ by \eqref{8.9}.
On the other hand the reduction of $B/\sqrt2$ on its first
leg is also $BB^*/2$. Contracting the two matrices gives
\begin{equation}\label{8.11}
 \Tr(BB^*)=2,\qquad \Tr\bigl((BB^*)^2\bigr)=2 .
\end{equation}
Every singular slice therefore has singular values $1,1,0$.
In fact its two possible nonzero squared singular values have
both sum and sum of squares equal to two.

We first allow independent orthonormal bases on the three legs.
The determinant on $W$ is a homogeneous cubic, so it vanishes
at some nonzero vector over $\C$. By singular value decomposition
choose a normalized slice $B=\operatorname{diag}(1,1,0)$.
Choose a second slice $C$ of the same norm orthogonal to $B$
and with $C_{33}=0$. These are two homogeneous linear conditions
on $W$. Write
\[
 C=\begin{pmatrix}A&u\\ v^*&0\end{pmatrix}.
\]
Applying \eqref{8.11} to $(B+zC)/\sqrt{1+|z|^2}$
and comparing the coefficient of $z\bar z$ after clearing
denominators gives
\[
 \Tr(BB^*CC^*)+\Tr(B^*B C^*C)=2 .
\]
The left side is $2\|A\|_{\rm HS}^2+\|u\|^2+\|v\|^2$. Comparing
with $\Tr(CC^*)=2$ gives $A=0$. Now $C$ is singular, so
$\|u\|=\|v\|=1$ by \eqref{8.11}.

Complete $B,C$ to an orthogonal slice basis $B,C,D$ of norm
$\sqrt2$. By the one-site reductions,
\[
 BB^*+CC^*+DD^*=B^*B+C^*C+D^*D=2I .
\]
Consequently $DD^*=\operatorname{diag}(I_2-uu^*,1)$ and
$D^*D=\operatorname{diag}(I_2-vv^*,1)$. The three left kernels
are the last coordinate line, $u^\perp$ in the first plane and
the line of $u$. The right kernels are the analogous lines for $v$.
In particular the three left kernels are mutually orthogonal,
as are the three right kernels.

Let $L$ and $K$ be unitaries with columns spanning the kernels
of the adjoints and the kernels of the matrices, respectively, in
this order. Transform each matrix $M$ to $L^* M K$. On the two
tensor legs this is $L^*\otimes K^{\rm T}$. Slice $i$ now has row
and column $i$ zero and is unitary on its complementary two-by-two
block. Two different slices share just one possible
entry, the remaining diagonal one. Orthogonality forces at least
one of the two entries to vanish. In a two-by-two unitary the
diagonal moduli agree, so at most one slice has a nonzero diagonal.
Relabel it as the third if necessary. By rephasing rows and
columns $1,2$ the first two slices can be written as
\[
 E_{23}+E_{32},\qquad E_{13}+E_{31},
\]
where $E_{ij}$ are matrix units. Congruence by $S\oplus1$ with
$S\in U(2)$ preserves their span and acts by unitary congruence
on the third block. The binary quadratic argument above makes
that block antidiagonal. A unitary change of the first two
slice vectors restores the displayed pair. This change is allowed
by the scaled isometry from the first leg.

Thus there are three orthonormal bases $(x_i),(y_j),(z_k)$ such
that the coefficients of $\sqrt6\,w$ in $x_i\otimes y_j\otimes z_k$
have modulus one when $i,j,k$ are distinct and vanish otherwise.
We must recover a \emph{common} site basis. By \eqref{8.10}
the third-leg slices span the same $W$ as the first-leg slices.
In the bases $x,y$ they span the three lines of
\begin{equation}\label{8.12}
 x_i\otimes y_j-p_{ij}\,x_j\otimes y_i,
 \qquad (i,j)=(1,2),(2,3),(3,1)
\end{equation}
for phases $p_{ij}$. Extend by $p_{ji}=\bar p_{ij}$ and $p_{ii}=1$.
The reflection $I-2P$ therefore sends $x_i\otimes y_j$ to
$p_{ij}x_j\otimes y_i$. In these coordinates the determinant
on $W$ is
\begin{equation}\label{8.13}
 (1-p_{12}p_{23}p_{31})\,s_{12}s_{23}s_{31}
\end{equation}
for coefficients $s_{ij}$ on the three displayed vectors. Only
the two cyclic permutations contribute to this determinant.

If the determinant is identically zero, write $p_{ij}=d_i/d_j$
with $|d_i|=1$, possible since their cyclic product is one.
Define a unitary $Gx_i=d_i y_i$. Then $R=(G^*\otimes G)F$
on every $x_i\otimes y_j$. An eigenbasis of $G$ realizes
\eqref{8.7} with $\pi$ the identity.

Otherwise the singular locus in $W$ is the union of three
distinct planes. Their pairwise intersections are intrinsically
the three lines in \eqref{8.12}, since these planes
are precisely the maximal linear subspaces in the singular locus.
For each such line, take the orthogonal complement of its first
tensor support, that is, the kernel of the reduction onto the
first site. This recovers the unordered three lines of the $x_i$.
Doing the same with the first-leg slices, now in bases $y,z$,
recovers the lines of the $y_i$ from the very same subspace $W$.
Indeed the second calculation changes the determinant only by
a nonzero factor from the change of row and column bases. The two
unordered sets coincide. Write $y_i=c_i x_{\pi(i)}$
with unit phases $c_i$. We obtain \eqref{8.7}
in the common basis $e_i=x_i$ with $q_{ij}=p_{ij}c_i/c_j$.

Finally \eqref{8.7} is a unitary involution with
partial trace $I$ before imposing the condition on $h$. On input
$e_i\otimes e_{\pi(j)}\otimes e_{\pi^2(k)}$ the braid products
have the same output labels. Their coefficients are
\[
 q_{ij}q_{\pi(i)\pi(k)}q_{jk}
 \quad\text{and}\quad
 q_{\pi(j)\pi(k)}q_{ik}q_{\pi(i)\pi(j)} .
\]
Equality says that $q_{ij}q_{jk}q_{ki}$ is unchanged by $\pi$.
Repeated labels give one. For distinct labels this is precisely
$h^{\operatorname{sgn}(\pi)}=h$, proving necessity and sufficiency.
Together with theorem~\ref{24} this proves the dimension
claim.
\end{proof}

The same argument tests local equivalence within the case $T=I$.
Its phase in \eqref{1.2} must be one. If $h=1$, take $q_{ij}=d_i/d_j$
and $G e_i=d_i e_{\pi(i)}$. Then $R=(G^*\otimes G)F$. Its class is determined by the
eigenvalues of $G$ up to a common phase, since a nonzero simple
tensor determines its factors up to reciprocal scalars. If
$h\ne1$, \eqref{8.13} forces every equivalence to permute
and rephase the three basis lines. Explicitly, $e_i\mapsto a_i e'_{\rho(i)}$
intertwines the two matrices exactly when
\[
 \pi'=\rho\pi\rho^{-1},\qquad
 q'_{\rho(i)\rho(j)}=q_{ij}\frac{a_j a_{\pi(i)}}{a_i a_{\pi(j)}} .
\]
The two cases are disjoint by the vanishing or nonvanishing of
the determinant polynomial on $W$.

\subsection{A sparse four-dimensional example}\label{sec:8.4}

The following curve has an additional continuous symmetry, so the
regularity argument does not apply. Number the two bases from zero
in this subsection. Put
\begin{equation}\label{8.14}
 \psi=\frac{e_0\otimes f_1+2e_1\otimes f_0}{\sqrt5},\qquad
 U_z=zI+(z^2-z)|\psi\rangle\langle\psi| .
\end{equation}
Applying $\operatorname{diag}(1,e^{\ii s})$ in both bases preserves
the line of $\psi$.

\begin{theorem}\label{27}
Let $a=b=2$ and $z=e^{\ii\theta}$ with $0<\theta<1/16$.
For every $t\in\mathbb T$ the operators $R(t,U_z)$ are outside
the generated class, even with independent mixed flip phases.
At fixed $t$ they are pairwise locally inequivalent and tend to
$R(t,I)$. For $z=(64+\ii)/(64-\ii)$ the involution
$S_{U_z}=-\ii R(\ii,U_z)$ is a $16\times16$ matrix over $\Q(\ii)$
with exactly twenty nonzero entries.
\end{theorem}

\begin{proof}
The orthogonal complement of $\psi$ has eigenvalue $z$ and its
line has eigenvalue $z^2$. Hence
\begin{equation}\label{8.15}
 \|U_z-I\|_{\rm op}<1/8,\qquad \spec U_z=\{z,z,z,z^2\}
 \quad\text{as a multiset}.
\end{equation}
Indeed $|z^h-1|\le h\theta$ for $h=1,2$. This multiset cannot be
invariant under $w\mapsto\eta/w$, since the triple and simple
eigenvalues would require $\eta=z^2$ and $\eta=z^4$ respectively.
Also $U_z$ is never product diagonal, since its simple eigenline
has Schmidt rank two. If $H\otimes I$ preserves this line, comparison
of the $f_1$ and $f_0$ coefficients shows that $H$ acts by the same
scalar on $e_0$ and $e_1$. The same conclusion holds on the other
leg. This verifies the second hypothesis of lemma~\ref{18}.

For a single untwisted preimage, the direct-sum argument of
section~\ref{sec:7} and lemmas~\ref{18}
and~\ref{19} exclude the direct sum and monomial possibilities.
The reduction of group type to monomiality in dimension four
used no regularity.

It remains to exclude tensor products without assuming that $U_z$
is regular. Proposition~\ref{7} supplies an untwisted factor
$N_1$ with a nontrivial partial trace algebra, because $\Tr R=0$.
Unless it already occupies the full site, it has dimension two
and that algebra splits the site into lines. Let $D$ be the
projection onto one of those lines tensored with the remaining
identity. Its rotations are local symmetries of $R(t,U_z)$,
so $D$ commutes with $P$. If $D=P$ or $Q$, the calculation
\eqref{6.9} for $r=1$ gives \eqref{6.10}, ruled out by
\eqref{8.15}. Otherwise $\operatorname{im} D$ meets each plane
in one line.

If the other two-dimensional factor is twisted, restrict the
braid-image tower of $N_1$ to tensor powers of the chosen line.
Every adjacent generator acts there by the same scalar by
\eqref{2.3}. These restrictions are compatible characters
and give a twisted presentation on the remaining site. Its
two-site operator is the restriction of $R(t,U_z)$ to
$(\operatorname{im}D)^{\otimes2}$. Its trace is $\ii-\ii=0$,
since the two mixed lines are exchanged. This contradicts
proposition~\ref{7}.

If both two-dimensional factors are untwisted, any additional
one-dimensional factors have scalar two-site image. Taking partial
traces of products in the two remaining factors gives
\[
 P\in\Talg(R(t,U_z))\subseteq\Talg(N_1)\otimes\Talg(N_2).
\]
If either algebra on the right is scalar, the rank-two projection
$P$ must be aligned with the other factor, already excluded.
Otherwise there are four product lines and $P$ selects two.
An entire row or column would again give alignment. Thus $P$
selects a diagonal pair in the two-by-two array. A line in $A$ and
one in $B$ now share one coordinate. Each $N_j$ acts by a phased
flip on its line basis. Products of powers of these two operators
can only preserve this ordered pair of lines or exchange it,
since one coordinate agrees. Strict exchange forces the second
option for the image under $R(t,U_z)$. This would diagonalize
$U_z$ in product bases, a contradiction.

The invariant $|\Tr(FR)|=2(3\cos\theta+\cos2\theta)$ decreases
strictly on the interval. The rational phase has argument
$2\arctan(1/64)<1/16$. In the ordered basis of $AB$ the middle
two coordinates of $U_z$ form the block
\[
 \frac15\begin{pmatrix}
 4z+z^2&2(z^2-z)\\ 2(z^2-z)&z+4z^2
 \end{pmatrix},
\]
and the two outer diagonal entries are $z$. Each mixed map has six
nonzero entries and the two pure blocks each have four. This also
gives the stated field of definition.
\end{proof}

The supplementary material lists the twenty entries in the
lexicographic tensor basis of $(e_0,e_1,f_0,f_1)$. Its exact
matrix checks concern the braid relation, involutivity and traces.
The exclusions of presentations above are independent of those checks.

\section{The enhanced trace and linking numbers}\label{sec:9}

For an enhancement \eqref{2.8} and a braid $b$ on $n$ strands with
exponent sum $w(b)$, Turaev's invariant \cite{Tur} is
\begin{equation}\label{9.1}
 I(\widehat b)=\alpha^{-w(b)}\beta^{-n}
       \Tr\bigl(\rho_{R,n}(b)\mu^{\otimes n}\bigr).
\end{equation}
Indeed $\mu^{\otimes n}$ commutes with the braid image, which gives
conjugation invariance by cyclicity. Under stabilization by
$\sigma_n^{\pm1}$, tracing the last site inserts $L_\pm(\mu)$ on
site $n$ next to its original weight. The trace thus acquires
$\alpha^{\pm1}\beta$, exactly cancelled by the two prefactors.
Markov's theorem \cite{KT} gives invariance of the oriented closure.
The unknot has value $\Tr\mu/\beta$.

Let $L_1,\ldots,L_m$ be the oriented components of a nonempty
link $L$, write $[m]=\{1,\ldots,m\}$ and set
\begin{equation}\label{9.2}
 h(S)=\sum_{\substack{r\in S\\s\notin S}}\lk(L_r,L_s)
 \qquad(S\subseteq[m]).
\end{equation}
Each pair of components separated by $S$ is counted once.

\begin{corollary}\label{28}
For $R(t,U)$ in the equal row take the enhancement parameters
$(\alpha,\beta)=(\ii,1)$, and in the unequal row take $(1,1)$.
The canonical weights are $(P-Q)/k$ and $P/a+Q/b$, respectively.
For every invertible weight at the specified parameters the
invariant, with $\lambda=t^2$, is
\begin{equation}\label{9.3}
 \begin{aligned}
 I_{\rm eq}(L;\lambda)&=\sum_{S\subseteq[m]}
                (-1)^{|S|}(-\lambda)^{h(S)},\\
 I_{\rm neq}(L;\lambda)&=\sum_{S\subseteq[m]}\lambda^{h(S)} .
 \end{aligned}
\end{equation}
In particular the equal row at $\lambda=1$ gives
\begin{equation}\label{9.4}
 I_{\rm eq}(L;1)=
 \begin{cases}
 2^m,&\displaystyle\sum_{s\ne r}\lk(L_r,L_s)
          \text{ is odd for every }r,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
\end{corollary}

\begin{proof}
Equation \eqref{2.9} gives the canonical weights. For any
invertible enhancement, proposition~\ref{1} and \eqref{2.11}
give $\mu=\mu_A\oplus\mu_B$. In the equal case the two traces
are $1,-1$ and in the unequal case they are $1,1$.
On the mixed space compatibility is $[U,\mu_A\otimes\mu_B]=0$.
Together with invertibility these conditions suffice, since
the pure crossings are scalar. They also ensure that sorting by
$(F_{AB}U)^*$ in lemma~\ref{10} takes a product of weights
to the corresponding ordered product.

Only label words fixed by the braid permutation contribute to
the trace. They are exactly the choices of a label on each component
of the closure. Let $S$ consist of the components labelled $B$.
A mixed crossing in sorted coordinates contributes $t$ or $t^{-1}$
according to its sign. Its total signed count is $2h(S)$, so the
mixed factor is $\lambda^{h(S)}$. The unequal formula follows
because all pure crossings and both block traces contribute one.

For the equal case write $w_A,w_B$ for the signed counts within
each colour, and $n_B$ for the number of strands labelled $B$.
Then $w(b)=w_A+w_B+2h(S)$. The contribution in \eqref{9.1} is
\[
 \ii^{-w(b)}\ii^{w_A}(-\ii)^{w_B}(-1)^{n_B}\lambda^{h(S)}
 =(-1)^{|S|}(-\lambda)^{h(S)} .
\]
Indeed the sign of the induced permutation on the $B$ strands is
$(-1)^{w_B}=(-1)^{n_B-|S|}$, since the permutation has $|S|$
cycles. Summing proves \eqref{9.3}.
Modulo two, $h(S)$ is the sum over $r\in S$ of the total linking
number of component $r$, since pairs inside $S$ are counted twice.
At $\lambda=1$ the sum factors into a product of $m$ factors,
each two for an odd total and zero for an even total. This proves
\eqref{9.4}.
\end{proof}

For a two-component link of linking number $\ell$, the four
subsets give
\begin{equation}\label{9.5}
 I_{\rm eq}=2-2(-\lambda)^\ell,\qquad I_{\rm neq}=2+2\lambda^\ell.
\end{equation}
Thus $\lambda=\ii$ distinguishes $\ell=0$ and $\ell=2$ in the
equal case while retaining finite braid images. When $-\lambda$
has infinite order, the equal-case value determines the signed
integer $\ell$. For odd $m$ complementary subsets cancel in
$I_{\rm eq}$, so every knot gives zero at every phase. In the
unequal case every knot gives two. In particular the two involutive
specializations give zero and $2^m$, respectively. Multiplication
of $R$ by $-\ii$ in \eqref{6.4} is compensated by the
same change of $\alpha$ in \eqref{9.1}.

\section{Three states with a plane and a line}\label{sec:10}

Theorem~\ref{12} fixes the two pure crossings. We now allow
\emph{both} pure crossings to vary. We will determine all the
counterexamples in dimension three that admit any nontrivial
orthogonal splitting with strict exchange. In particular this
covers every counterexample with nonscalar partial trace, by
proposition~\ref{1}.

\subsection{A valuation obstruction from three and seven strands}\label{sec:10.1}

After normalizing the line crossing to one, the Bell crossing on
the plane may be $wB$ for an arbitrary phase $w$. The number
$(1+2\sqrt2\,w)^2/3$ can be nonreal. Also the pure and mixed
phases can vary independently. For this reason the second test
of proposition~\ref{7} need not apply.

\begin{lemma}\label{29}
Put $\zeta=\exp(\ii\pi/4)$ and let $w,t\in\mathbb T$. The multiset
\begin{equation}\label{10.1}
 1,\quad w\zeta,\ w\zeta,\quad w\zeta^{-1},\ w\zeta^{-1},
 \quad t,\ t,\quad -t,\ -t
\end{equation}
cannot be the spectrum at level two of a unitary braid element in
a twisted group-algebra tower with inclusion-compatible
representations on tensor powers of $\C^3$.
\end{lemma}

\begin{proof}
Suppose such a tower exists. Write $x_j=\Phi_n(r_j)$, leaving the
level $n$ implicit. All the $x_j$ are conjugate, and
$x_1=\Phi_2(r)\otimes I$ with the identity on the remaining sites.
For $\epsilon=\pm1$ put
\[
 S_\epsilon=1+2\sqrt2\,w^\epsilon,\qquad
 H_\epsilon=1+4t^{2\epsilon}.
\]
These are the traces of $\Phi_2(r)^\epsilon$ and
$\Phi_2(r)^{2\epsilon}$, respectively. Consider
\[
 \delta_n=x_1\cdots x_{n-1},\qquad \omega_n=x_1\delta_n .
\]
By lemma~\ref{6} the normalized trace on braid words is the
identity coefficient. In a product using each coordinate in
a single power this coefficient is the product of the individual
identity coefficients. The same holds in reverse order, since
only zero coordinates can contribute. Thus
\begin{equation}\label{10.2}
 \Tr \delta_n^\epsilon=\frac{S_\epsilon^{\,n-1}}{3^{n-2}},\qquad
 \Tr \omega_n^\epsilon=\frac{H_\epsilon S_\epsilon^{\,n-2}}{3^{n-2}} .
\end{equation}
For example the second normalized trace is
$(H_\epsilon/9)(S_\epsilon/9)^{n-2}$, and the space has dimension
$3^n$. We use no identification of $x_2$ with a specified local
matrix on the second and third sites. We will compare traces
for $n=3,7$. The trace identity itself uses the given tower,
including the passage to level $2n-1$ in lemma~\ref{6}.

\emph{Valuations of the two products.}
Conjugation by $\delta_n$ takes $x_j$ to $x_{j+1}$ for $j\le n-2$.
Moving the successive $\delta_n$ to the right in $(x_1\delta_n)^{n-1}$
therefore gives $\omega_n^{n-1}=\delta_n^n$. This common power commutes
with both $\delta_n,\omega_n$, hence with $x_1$ and all of its translates.
On each irreducible summand it is scalar.

Use an additive valuation $v$ extending the $3$-adic valuation,
with $v(3)=1$ and $v(0)=+\infty$. Only finitely many numbers
are needed, namely $w,t,\sqrt2,\zeta$ and the eigenvalues under
consideration through level seven. The field they generate over
$\Q$ embeds in an algebraic closure of $\Q_3$. Indeed one can
map a finite transcendence basis to algebraically independent
elements of $\Q_3$. At each step the elements algebraic over
the previously chosen countable field form a countable set,
whereas $\Q_3$ is uncountable. Extend the embedding over the
finite algebraic extension and pull back the $3$-adic valuation on the finite extension of $\Q_3$
generated by the images, using theorem~10.4 of \cite{Sutherland}.
We apply this embedding to scalar identities. All unitary
decompositions and inequalities for projections are over $\C$. In particular $v$ vanishes
on roots of unity and $v(a+b)\ge\min\{v(a),v(b)\}$, with equality
for distinct valuations.

On an irreducible summand of dimension $m$ let $\ell$ be the sum
of the valuations of the $m$ eigenvalues of $x_1$, counted with
multiplicities. Every eigenvalue of $\delta_n$ has the same valuation
since its $n$th power is the same scalar. Comparing determinants,
and doing the same for $\omega_n$, gives the respective valuations
\begin{equation}\label{10.3}
 (n-1)\ell/m,\qquad n\ell/m .
\end{equation}

\emph{The only possible valuations of the two phases.}
Write $a=v(w)$ and $b=v(t)$. If $a\ne0$ then
$v(S_\epsilon)=\min(0,\epsilon a)$. Apply
\eqref{10.3} to $\delta_3$ and its inverse. By the first
trace in \eqref{10.2},
\[
 2\min(0,\epsilon a)-1
 \ \ge\ 2\min(0,\epsilon a,\epsilon b)
 \qquad(\epsilon=\pm1).
\]
Indeed each eigenvalue on the left before taking the trace
has valuation at least twice the least valuation of a generator
eigenvalue. The positive sign forces $b<\min(0,a)$ and the
negative sign forces $b>\max(0,a)$. Hence $a=0$.

Use $+$ and $-$ as subscripts for $\epsilon=1,-1$, respectively.
If $b=0$ the same two traces give $v(S_+),v(S_-)\ge1/2$.
This is impossible, since
\[
 (S_+-1)(S_--1)=8
\]
would reduce to $1=8$ in residue characteristic three.
Replacing the braid generators by their inverses if necessary,
take $b>0$. Now $v(S_+)\ge1/2$ and $v(S_-)=0$ by the same
residue calculation. Also $v(H_-)=-2b$, so
\begin{equation}\label{10.4}
 v(\Tr \omega_n^{-1})=-2b-(n-2).
\end{equation}

\emph{The three-strand restriction.}
On a summand of dimension $m$ let $k$ be the total multiplicity
of $t,-t$ for $x_1$. These two values are separated from all the
others by their valuation $b$. In \eqref{10.3} we have
$\ell=kb$. We first show that at level three
\begin{equation}\label{10.5}
 k=m\qquad\text{or}\qquad 3k\le2m .
\end{equation}
Write $x=x_1$, $y=x_2$. The three matrices
$x^2,yx^2y^{-1},y^2$ each have a $t^2$-eigenspace of dimension
$k$. If $3k>2m$ their intersection contains a nonzero vector.
Their product is
\[
 x^2(yx^2y^{-1})y^2=x^2yx^2y=(xy)^3
\]
by the braid relation. It is scalar and acts on the intersection
by $t^6$. Its eigenvalue has valuation $6kb/m$ by
\eqref{10.3}, so $k=m$.

For $\sigma=\pm1$ let $h_n^\sigma$ be the dimension of the common
$\sigma t$-eigenspace of all generators at level $n$. Then
\begin{equation}\label{10.6}
 h_2^\sigma=2,\qquad
 h_n^\sigma\le\tfrac23 h_{n-1}^\sigma \quad(n\ge3).
\end{equation}
Indeed let $Q$ be the joint projection at level $n-1$, and $P$
the $\sigma t$-projection of the last generator at level $n$.
The former belongs to the preceding braid algebra, as the kernel
projection of the sum of the complementary spectral projections.
The latter is a polynomial in $x_{n-1}$ and has normalized trace
$2/9$. By inclusion the previous projection acts as $Q\otimes I$.
The zero-coordinate calculation of lemma~\ref{6} factors the
normalized trace of $(Q\otimes I)P$ since the last coordinate
is new. Hence
\[
 h_n^\sigma\le \Tr\bigl((Q\otimes I)P(Q\otimes I)\bigr)
 =3h_{n-1}^\sigma\cdot 2/9 .
\]
The inequality uses positivity of the compression and its identity
action on the intersection. In particular $h_3^\sigma\le1$
and $h_4^\sigma=0$.

On the summands with $k=m$, dividing the generators by $t$
gives representations of the symmetric group. At level three
$\omega_3/t^3$ acts there by a transposition. Its trace is the
multiplicity of the trivial representation minus that of the sign
representation. Indeed the difference of their averaging projections
is one third of the sum of the three transpositions, all conjugate.
Any common $t$- or $-t$-eigenline belongs to this part of the
representation.
The total contribution of these summands to $\Tr \omega_3^{-1}$ is
therefore $(h_3^+-h_3^-)t^{-3}$. On all other summands the
valuation of each eigenvalue of $\omega_3^{-1}$ is at least $-2b$ by
\eqref{10.5}. The value $-2b-1$ required by
\eqref{10.4} forces $h_3^+-h_3^-\ne0$. Its absolute
value is one by \eqref{10.6}. The term of valuation
$-3b$ therefore cannot cancel against the remaining terms.
Thus $-3b=-2b-1$
and $b=1$. Replacing $t$ by $-t$ if needed, we have
\begin{equation}\label{10.7}
 h_3^+=1,\qquad h_3^-=0,\qquad h_4^+=0 .
\end{equation}

\emph{The contradiction at seven strands.}
By \eqref{10.4}, $v(\Tr \omega_7^{-1})=-7$.
Unless $k=m$ on at least one summand, every eigenvalue of
$\omega_7^{-1}$ would have valuation $-7k/m>-7$. Such a summand
therefore exists. Dividing its generators by $t$ gives a nonzero
unitary representation of $S_7$. By inclusion compatibility
and \eqref{10.7} it has no alternating vector on the
first three letters and no invariant vector on the first four.
Conjugation gives the same restrictions on every triple and
quadruple. The contradiction can be seen using only sums of
transpositions.

Write $s_{ij}$ for the transposition matrices,
$L=\sum_{i<j}s_{ij}$ and $Y_i=\sum_{j\ne i}s_{ij}$. On each
triple $A$, put $L_A=\sum_{\{i,j\}\subset A}s_{ij}$. Vanishing
of the alternating projection gives
\[
 (ijk)+(ikj)=L_A-I\qquad(A=\{i,j,k\}),
\]
where the cycles denote their matrices. Thus the invariant
projection of this triple is $L_A/3$. Expanding the squares
and counting the three occurrences of each oriented cycle gives
\[
 \sum_{i=1}^7 Y_i^2
 =42I+3\sum_{|A|=3}(L_A-I)=15L-63I ,
\]
since each transposition belongs to five triples. For a unit
vector $\xi$ put $c=\langle\xi,L\xi\rangle$. As $\sum_i Y_i=2L$,
Cauchy--Schwarz gives
\[
 4c^2\le 7\sum_i\|Y_i\xi\|^2=7(15c-63),
 \qquad\text{hence}\qquad c\ge21/4 .
\]
In particular $\sum_A L_A=5L\ne0$, so some triple has a unit
invariant vector $\xi$. Take the triple to be $\{1,2,3\}$.
For each $j=4,5,6,7$ the average on the four letters kills $\xi$.
Using cosets of the triple subgroup this says
\[
 (I+s_{1j}+s_{2j}+s_{3j})\xi=0 .
\]
The three transpositions within the triple contribute $3$ to $c$,
the four sums over pairs meeting it once contribute $-4$,
and the six remaining
transpositions contribute at most $6$. Thus $c\le5$, a contradiction.
\end{proof}

\subsection{The three-state classification under strict exchange}\label{sec:10.2}

Denote by $R_{w,e,u,v}$ the operator of \eqref{5.3} with its plane
block $B$ replaced by $wB$. In particular $R_{1,e,u,v}=R_{e,u,v}$.
The line crossing can always be normalized to one by an overall
phase.

\begin{theorem}\label{30}
Suppose $R$ is a three-state unitary braid operator with a
nontrivial orthogonal splitting on which it strictly exchanges
the labels. Either $R$ is monomial in a common site basis, or
its local class has a unique representative of the form
$R_{w,e,u,v}$, with $w,u,v\in\mathbb T$ and $e\in\{0,1\}$.
These alternatives are disjoint. The nonmonomial classes form
two disjoint three-tori. Among them the generated classes are
exactly
\[
 e=0,\quad u=v
 \qquad\text{under the original rule},\qquad
 e=0
 \qquad\text{under the enlarged rule}.
\]
In particular these tests decide generation for every
three-state solution with $\Talg(R)\ne\C I$.
\end{theorem}

\begin{proof}
If there are three one-dimensional labels then a choice of
unit vectors gives a monomial basis. Otherwise take a plane
$W$ and a line $L$. Use a unit vector of $L$ to identify
both mixed spaces with $W$, write $C,D$ for the mixed unitaries
and $N$ for the pure plane crossing. On $WWL,LWW,LWL$,
respectively, the braid relation gives
\begin{equation}\label{10.8}
 [N,C\otimes C]=[N,D\otimes D]=0,\qquad CD=DC .
\end{equation}
We use the four unitary plane forms of \cite{Dye,CL}, with
a common change of basis on both sites as in theorem~8.1 of
\cite{CL}.

If $N$ is scalar or a scalar times the flip, diagonalize $C,D$
simultaneously. If $FN$ is diagonal and nonscalar, every unitary
$G$ with $[N,G\otimes G]=0$ is monomial in the displayed basis.
Indeed a nonmonomial two-by-two unitary has no zero entry, so
commutation of $G\otimes G$ with the diagonal $FN$ would equate
all four diagonal entries. This treats the scalar and phased
flip forms.

In the third form the lines of $e_1\otimes e_1$ and
$e_2\otimes e_2$ are exchanged with phases, and the other two
basis vectors have one common eigenphase $q$. A diagonal change
of site basis makes the two exchange phases equal to some $p$,
since their ratio can be multiplied by any fourth power of a
phase. In this basis
\[
 FN=\tfrac12(p+q)X\otimes X+\tfrac12(q-p)Y\otimes Y .
\]
If both coefficients are nonzero, the first tensor factors
obtained by slicing the second leg span $\C X+\C Y$. Conjugation
by each $G=C,D$ preserves this plane by \eqref{10.8}.
It preserves the traceless matrices and the Hilbert--Schmidt
inner product, hence also the remaining line $\C Z$. Thus both
matrices permute the two $Z$-eigenlines. If one coefficient
vanishes, both matrices preserve the line of the remaining Pauli
matrix under conjugation. In its eigenbasis $FN$ is diagonal
and both $C,D$ are monomial. This produces a single monomial
site basis in every case so far.

The fourth plane form is $wB$ after a simultaneous unitary
change of basis, as in corollary~\ref{14}. Multiplying
the plane crossing by $w$ leaves the compatibility calculation
of theorem~\ref{12} unchanged. Indeed the first commutator
in \eqref{10.8} gives $C=uY^e$ and the phase cancels
from conjugation by $wB$ in the equation for $DC$. This gives
$D=vY^e$ with no further restrictions. Here
\[
 T=\sqrt2\,w I_W\oplus I_L .
\]
The two moduli distinguish the labels. Comparing the line
eigenvalue first forces the overall phase to be one, and the
plane eigenvalue then fixes $w$. The remaining plane symmetries
fix $u,v,e$ as in theorem~\ref{12}. Compactness again gives
the stated topology.

To decide generation, take $t^2=uv$. The spectrum is exactly
\eqref{10.1}. Lemma~\ref{29} excludes the twisted
alternative in lemma~\ref{5}. In the polynomial alternative
$R=p(M)$ the plane projection now equals
$(T-I)/(\sqrt2\,w-1)$ and belongs to $\Talg(M)$. Thus $M$
exchanges the same labels. Its plane restriction $N_0$ satisfies
$w^{-1}p(N_0)=B$, so lemma~\ref{11} still forces $N_0=zB_s$.
The projected product-vector and group-type arguments in the proof
of theorem~\ref{12} depend only on this last identity. They
exclude both sources, including monomiality of $R$ itself by
taking $M=R$ and $p(X)=X$. For a direct sum the connected plane
symmetries are still scalar. Thus its summands are $W,L$ and
the polynomial on the mixed spaces must be a common multiple
of the given mixed flips, exactly as in that proof. Conversely,
the direct sum construction there works with $wB$ in place of
$B$, since multiplication by a phase preserves a twisted
coefficient solution. This proves both tests. The last assertion
follows by taking the simultaneous eigenspaces in \eqref{2.3}.
\end{proof}

At fixed $w$ the two tori of theorem~\ref{12} are thus recovered
with the Bell phase changed. For arbitrary $w$ the representation
class of $R_{w,e,u,v}$ is specified, among all three-state solutions,
by
\[
 \spec T=\{\sqrt2\,w,\sqrt2\,w,1\}\quad\text{with multiplicities},
 \qquad\Tr(R^2)=1+4uv .
\]
Indeed the proof of corollary~\ref{14} applies to the
plane restriction after division by $w$. Sorting as in
lemma~\ref{10} then removes the mixed unitary. Each pair
$(w,uv)$ leaves two circles of local classes, with exactly two
generated points under the original rule. The image at every
level $n\ge2$ is finite exactly when $w$ and $uv$ are roots of
unity. Necessity is visible on the generator eigenvalues, and
sufficiency follows from the finite plane groups of
corollary~\ref{13} after adjoining the finite scalar phases.

For example, $w=\ii$, $e=1$, $u=v=1$ gives a counterexample
to the enlarged rule with $\spec T=\{\ii\sqrt2,1\}$. It admits
no invertible enhancement by theorem~\ref{4}. More generally
a member of the two three-tori admits one precisely for $w=\pm1$.
Theorem~\ref{30} makes no classification claim for
three-state solutions admitting no splitting.

Such operators do exist. On a basis indexed by $\Z/3$ take
\[
 R(e_i\otimes e_j)=e_{2i-j}\otimes e_i .
\]
It is a unitary permutation. Both braid products take $(i,j,k)$
to $(2i-2j+k,2i-j,i)$ by direct substitution. Any summand
projection would commute on each leg with
$FR=\sum_i |e_i\rangle\langle e_i|\otimes g_i$,
where $g_i e_j=e_{2i-j}$. Commutation on the first leg forces
the projection to be diagonal because the $g_i$ are distinct.
On the second leg the $g_i$ act transitively, so the projection
is scalar. Here generation is immediate from monomiality, even
though a test requiring a splitting cannot decide it.

\clearpage
\subsection{A test using the input matrix}\label{sec:10.3}

The classification also gives a decision procedure that does not
require finding any of the plane normal forms. A single trace
against the flip suffices once the two partial trace eigenvalues
are known.

\begin{corollary}\label{31}
In dimension three solve the complex linear equations
\begin{equation}\label{10.9}
 [FR,H\otimes I]=[FR,I\otimes H]=0
 \qquad (H\in\End(V)).
\end{equation}
A nontrivial orthogonal splitting with strict exchange exists
exactly when the solution space contains a nonscalar matrix.
Assume this holds.
\begin{enumerate}
\item If $\sqrt2$ is absent from the singular values of $T$,
then $R$ is monomial in a common site basis.
\item Otherwise $R$ is nonmonomial. The normal matrix $T$ has a
double eigenvalue $\mu$ of modulus $\sqrt2$ and a simple
eigenvalue $\nu$ of modulus one. The local class meets $\cG_3$
if and only if
\begin{equation}\label{10.10}
 \bigl|\Tr(FR)-\mu-\nu\bigr|=4 .
\end{equation}
For the enlarged rule let $P=(T-\nu I)/(\mu-\nu)$, $Q=I-P$.
The corresponding criterion is
\begin{equation}\label{10.11}
 \bigl|\Tr\bigl(FR(P\otimes Q)\bigr)\bigr|=2 .
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
The solutions of \eqref{10.9} form a unital $*$-algebra
since $FR$ is unitary. A nonscalar solution has a nonscalar
Hermitian real or imaginary part. A proper nonzero spectral
projection of that part solves the same equations. The flip
then turns commutation on each leg into strict exchange of the
projection and its complement. Conversely any such splitting
provides a solution by taking a summand projection.

For three line labels $T$ has three unit-modulus entries.
For a plane and a line use the plane cases in the proof of
theorem~\ref{30}. A scalar plane crossing gives
two singular values equal to two on the plane. A phased flip
gives its two diagonal phases in the partial trace, and the
third plane form gives $qI$ there. Only the Bell form gives
$\sqrt2$. Theorem~\ref{30} proves the monomiality
assertions in both directions.

Write $R$ in the last case as $\nu R_{w,e,u,v}$ in a suitable
basis. Thus $\mu=\nu w\sqrt2$. The trace of $FR$ on $W\otimes W$ equals $\mu$, since
$\Tr(F_{WW}(X\otimes Z))=\Tr(XZ)=0$ and $\Tr F_{WW}=2$.
The restriction to $L\otimes L$ contributes $\nu$. On the two mixed spaces
$FR$ acts by $\nu uY^e$ and $\nu vY^e$. As $\Tr Y=0$ we get
\[
 \Tr(FR)-\mu-\nu=
 \begin{cases}2\nu(u+v)&e=0,\\0&e=1,\end{cases}
 \qquad
 \Tr\bigl(FR(P\otimes Q)\bigr)=
 \begin{cases}2\nu u&e=0,\\0&e=1.\end{cases}
\]
Since $|u+v|=2$ precisely for $u=v$, the two tests follow.
The flip commutes with every simultaneous change of basis,
and an overall phase disappears on taking absolute values.
\end{proof}

For a nonscalar $T$ one can omit the linear solve, since $T$
itself satisfies \eqref{10.9} by proposition~\ref{1}.
For instance $R_{0,1,-1}$ and $R_{1,1,1}$ from
section~\ref{sec:5} both give zero in \eqref{10.10}.
The left side of \eqref{10.11} is two for the first and
zero for the second.

\section{Conclusion}\label{sec:11}

The first failure of the proposed rules occurs in local dimension
three, and the first involutive failure in dimension four.
In dimension three a nontrivial orthogonal splitting with label
exchange leaves only monomial solutions and two three-tori of
Bell--line classes. On these tori the generated points form a
two-torus in the scalar mixed branch. Every three-state unitary involution satisfying
the braid equation is monomial in a single site basis.
The Cayley transform gives real rational involutions outside
the generated class for any two prescribed sizes at least two. For every pair of sizes
$a,b\ge2$ an entire component of involutions has the same
symmetric-group representations at all levels, with only a
lower-dimensional set of possible generated points. Thus even agreement with a generated solution
at every braid level cannot decide local generation.

The two models also indicate which part of a gluing rule needs
to change. Independent scalar phases suffice for the scalar
Bell--line branch. They leave the other branch and the involutive
counterexamples outside the enlarged class. For scalar pure
blocks the forward unitary is completely free, while the reverse
map is fixed up to a phase. For more general pure blocks the
linear algebra in \eqref{4.4} and the reflection equations
\eqref{4.5} specify the extra compatibility required.
The three-state operators without such a splitting still
require separate analysis. Determining the generated locus inside
the exceptional sets of
theorem~\ref{21} remains open.

The results concern local generation in the convention of
\eqref{1.2}. In particular the involutions give no counterexample
to a finiteness or virtual-abelianity assertion about braid images.

\appendix

\section{Rational involutions for prescribed block sizes}\label{app:A}

The table in \eqref{8.3} chooses one splitting in each
dimension. Here we keep the splitting fixed. For example one may
require $3+6$ in dimension nine or $4+4$ in dimension eight.
The measure assertion in theorem~\ref{21} alone says nothing
about a prescribed real curve in the unitary group.

\begin{theorem}\label{32}
Let $2\le a\le b$, $d=a+b$, and take the corresponding row of
\eqref{6.2}. Use $X$ and $U_s$ from \eqref{8.4}.
For
\begin{equation}\label{A.1}
 \epsilon=(32d)^{-d},\qquad 0<s\le\epsilon^{20},
\end{equation}
there is a neighbourhood of $U_s$ in $U(ab)$ on which $R(t,U)$
is outside the generated class up to \eqref{1.2}, for all
$t\in\mathbb T$ simultaneously and even under the enlarged rule.
In particular the component of $S_I$ for \emph{each} such pair
contains a curve of pairwise locally inequivalent real involutive
counterexamples with dense rational points.
\end{theorem}

\begin{proof}
The regularity, norm estimate and strict trace comparison in
theorem~\ref{24} use no arithmetic condition on the sizes.
In particular $U_s$ is regular and $\|U_s-I\|_{\rm op}<1/(ab)$.
We work with these two open conditions. By lemma~\ref{17}
a presentation would give a polynomial preimage or a common
factor of size $c>1$ as in \eqref{6.8}. We exclude them in turn.

\emph{A block version of the Fourier estimate.}
The direct sum and group-type alternatives are already excluded
by section~\ref{sec:7} and lemma~\ref{20}.
For a monomial preimage $N$, use the graph in lemma~\ref{18}.
If the basis is adapted or the graph is connected, that proof and
lemma~\ref{19} make $U$ diagonal in a product basis, contrary
to regularity. Otherwise all components have the same size and
rank and meet both labels. Write $A_i,B_i$ for their parts in the
two labels. If there are $m>1$ components then $m$ divides both
$a,b$. By the rectangle argument and strict exchange, $N$ permutes
the $2m^2$ spaces $A_i B_j,B_i A_j$, all of the same dimension.

Fix a source space $A_i B_j$. On its cycle of length $l\le2ab$,
identify the successive spaces by powers of $N$ and diagonalize
the unitary return map $N^l$ on the source. Each return eigenvector
and its successive translates give a cyclic shift with a phase at
the last step. Rephasing makes this a scalar times the usual shift.
These cycles of vectors are mutually orthogonal and span the whole
cycle of spaces. On this mixed space $t^{-1}p(N)$ is an involution.
Its compression from $A_i B_j$ to $B_j A_i$ is zero if the target
is outside the cycle. Otherwise its singular values are moduli of
Fourier coefficients of signs on $l$ points, one per return
eigenvector, exactly as in lemma~\ref{19}. Indeed the
translates in the target of the chosen return eigenbasis form
an orthonormal basis there. The compression is diagonal between
these two bases, with entries given by the Fourier coefficients
up to phases.
The compression differs from the unitary flip by less than $1/(ab)$
in operator norm, so all its singular values exceed $1-1/(ab)$.
That lemma's estimate forces them all to be one. Thus the image
lies entirely in $B_j A_i$ and $U$ preserves every $A_i B_j$.
The projection onto $A_1$ now contradicts regularity.

\emph{An identity forced by a common factor.}
Write $A=A_0\otimes D$, $B=B_0\otimes D$ with
$\dim D=c>1$, $\dim A_0=r\le h=\dim B_0$.
Group $AB$ in the order $A_0 B_0,D D$. Write $\Xi=I\otimes F_c$
and let $E$ be the Hilbert--Schmidt projection onto
$\End(A_0 B_0)\otimes I_{D D}$, given by the normalized partial
trace on $D D$ followed by tensoring with its identity.
We claim the necessary condition
\begin{equation}\label{A.2}
 L=E(U),\qquad \Xi L^* U\Xi=U^*L .
\end{equation}
Indeed use \eqref{6.9} and \eqref{6.11} with
$D_1 C_0=\sum_\nu\nu E_\nu$. The two mixed maps are
\[
 \sum_\nu C_0 E_\nu\otimes K_\nu,\qquad
 \sum_\nu \nu E_\nu C_0^*\otimes K_\nu .
\]
The $K_\nu$ are unitary and the product of the maps is $t^2 I$,
so $K_\nu^2=t^2\nu^{-1}I$. Write $K_\nu=t z_\nu S_\nu$
with $z_\nu^2=\nu^{-1}$ and $S_\nu$ a self-adjoint involution.
On removing $t$ and the flip from the first map we get
\[
 U=\sum_\nu G E_\nu\otimes V_\nu,\qquad
 G=F_{A_0 B_0}^* C_0\sum_\nu z_\nu E_\nu,\qquad V_\nu=F_c S_\nu .
\]
Here $G$ is unitary and $F_c V_\nu F_c=V_\nu^*$. Hence
$\tr_{c^2}V_\nu$ is real and
$L^*U=\sum_\nu E_\nu\otimes(\tr_{c^2}V_\nu)V_\nu$.
This proves \eqref{A.2} even if $L$ is singular.

\emph{Passing to the skew-symmetric matrix.}
In the rest of the proof $\|\cdot\|$ denotes the unnormalized
Hilbert--Schmidt norm. If $U=U_s$ satisfies
\eqref{A.2}, then
\begin{equation}\label{A.3}
 \bigl\|(X-E(X))+\Xi(X-E(X))\Xi\bigr\|
 \le 8s\|X\|^2 < \epsilon^{16}.
\end{equation}
In fact $\|U_s-I\|\le2s\|X\|$ and
$\|U_s-I-2sX\|\le 2s^2\|X\|^2$ by the resolvent formula.
Since $E$ preserves adjoints and is contractive, expansion of
$L^*U_s$ gives $I+2s(X-E(X))$ with error at most
$8s^2\|X\|^2$, including the product of the two increments.
Use \eqref{A.2}, take norms and divide by $2s$.
The last bound follows from $\|X\|\le 4d^2<\epsilon^{-1}$.

For $r=h=1$ we have $E(X)=0$. The two partial traces of $X$
have norms in ratio two and their norms differ by
$(\Tr D_a)\|J_a\|\ge1$, independently of the two unitary
identifications with $D$. Taking a partial trace of $X+\Xi X\Xi$
would give a sum of these matrices of norm at least one. This
contradicts \eqref{A.3} since the partial trace
has norm $\sqrt c$ for Hilbert--Schmidt norms.

\emph{A spectral gap for two matrix pencils.}
It remains to exclude $h\ge2$. Use the Hermitian matrices
\[
 \ii X=H_1\otimes K_1+H_2\otimes K_2,\qquad
 (H_1,H_2)=(2\ii J_a,D_a),\quad (K_1,K_2)=(D_b,\ii J_b).
\]
Every real unit linear combination in either pair has norm less
than $\epsilon^{-1}$ and consecutive eigenvalues separated by
more than $4\epsilon$. To see the gap, write the combination as
$T=u\ii J_n+vD_n$ with $u^2/k^2+v^2=1$, $k=1$ or $2$.
If $|u|\le1/8$, perturbation of the diagonal gives gaps at least
$|v|-4|u|>1/4$. Otherwise a corner entry of the adjugate of
$\lambda I-T$ has modulus $|u|^{n-1}$ by triangularity of the
corresponding minor. At an eigenvalue the adjugate is therefore
nonzero, and in an eigenbasis its norm is the product of all
$n-1$ distances to the other eigenvalues. Each distance is at
most $2\|T\|_{\rm op}\le4d$, so every gap is at least
$8^{1-n}(4d)^{2-n}>4\epsilon$.

Choose a real orthonormal basis $(F_j)_{0\le j<c^2}$ of the
Hermitian matrices on $D$ with $F_0=I/\sqrt c$. In the two site
identifications expand
\[
 H_i=\sum_j A_{ij}\otimes F_j,\qquad
 K_i=\sum_j B_{ij}\otimes F_j .
\]
Removing the terms $j>0$ leaves a matrix with all multiplicities
divisible by $c$. By the min--max principle, perturbation in
operator norm by less than $2\epsilon$ cannot create a repeated
eigenvalue in either pencil. Thus for every real unit pair
$(v_1,v_2)$ we have
\begin{equation}\label{A.4}
 \sum_{j>0}\Big\|\sum_i v_i A_{ij}\Big\|^2\ge\epsilon^2,\qquad
 \sum_{j>0}\Big\|\sum_i v_i B_{ij}\Big\|^2\ge\epsilon^2 .
\end{equation}

\emph{An approximate reducing space for the second pair.}
Choose a real unit functional $f$ on the Hermitian matrices on
$A_0$ such that $|f(A_{1j})|\ge\epsilon/c$ for some $j>0$,
possible by \eqref{A.4}. Put $x_{ij}=f(A_{ij})$.
By singular value decomposition we can arrange
\[
 (x_{ij})_{i=1,2,\ j>0}=
 \begin{pmatrix}p&0&0&\cdots\\0&q&0&\cdots\end{pmatrix},
 \qquad p\ge q\ge0,\qquad p\ge\epsilon/c\ge\epsilon^2 .
\]
On the left this uses the same real orthogonal mixing of the two
$H_i$ and the two $K_i$, preserving $\ii X$ and
\eqref{A.4}. On the right we change the traceless
basis on both copies of $D$. Retain the same symbols after these
changes.

For $(j,k)\ne(0,0)$ compare the $F_j\otimes F_k$ coefficient
of $\ii$ times the expression in \eqref{A.3}.
Projection by $E$ removes all but the $(0,0)$ term, and conjugation by
$\Xi$ swaps $j,k$. Taking the coefficient and then applying $f$
on the $A_0$ leg are contractions in Hilbert--Schmidt norm. Thus
with $\rho=\epsilon^{16}$ we have
\begin{equation}\label{A.5}
 \Big\|\sum_{i=1}^2 (x_{ij}B_{ik}+x_{ik}B_{ij})\Big\|\le\rho .
\end{equation}
With $j=1$, $k>0$ this bounds every $\|B_{1k}\|$ except
$\|B_{12}\|$ by $\rho/p$. By \eqref{A.4},
$\|B_{12}\|\ge\epsilon/2$, since $c\rho/p<\epsilon/2$.
The remaining inequality $\|pB_{12}+qB_{21}\|\le\rho$ implies
$q\|B_{21}\|\ge p\epsilon/2-\rho$. Thus $B_{21}\ne0$ and
$q\ge\epsilon^5$, using $\|B_{21}\|\le\epsilon^{-1}$.

Project the matrices on $B_0$ orthogonally off the line of $B_{21}$,
denoting this by a superscript $\perp$. With $j=1,2$ and $k>0$,
\eqref{A.5} now gives
$\|B_{ik}^\perp\|\le\rho/q\le\epsilon^{11}$ for both $i$.
Taking $k=0$ in the same two rows gives
\[
 \|B_{i0}^\perp\|\le(\rho+2\epsilon^{-1}\epsilon^{11})/q
 \le3\epsilon^5 .
\]
Here $|x_{i0}|\le\epsilon^{-1}$ by the pencil norm bound.
Consequently each $K_i$ lies within $3\epsilon^5+c\epsilon^{11}
<\epsilon^4$ of $B_{21}\otimes\End(D)$.

Take the projection $P$ onto an eigenline of $B_{21}$ tensored
with $I_D$. It is proper since $h\ge2$. The approximating matrices
commute with $P$. Undoing the orthogonal mixing yields
\[
 \|[D_b,P]\|,\ \|[J_b,P]\|\le 4\epsilon^4=:\eta
\]
in the original basis of $B$. The first inequality bounds the
off-diagonal part of $P$ by $\eta$, since distinct diagonal entries
of $D_b$ differ by at least one. As $\|J_b\|_{\rm op}\le2$,
the commutator of $J_b$ with the diagonal part has norm at most
$5\eta$. Thus consecutive diagonal entries differ by at most
$5\eta$, and $\|P-P_{11}I\|\le(1+5b^{3/2})\eta<1/2$.
A nonzero proper orthogonal projection has operator-norm distance
at least $1/2$ from every scalar. This contradiction proves the
exclusion.

For each possible $c$ the set satisfying \eqref{A.2}
in \emph{some} pair of site identifications is closed, by
compactness of the two unitary groups of identifications. There
are finitely many $c$. Removing those closed sets from the initial
open conditions proves the neighbourhood assertion. The trace
comparison and rationality in theorem~\ref{24} finish the
proof.
\end{proof}

For the sizes in \eqref{8.3} the much larger interval in
theorem~\ref{24} is available. For $4+4$ and $3+6$
the uniform choice \eqref{A.1} at its upper endpoint gives
$s=256^{-160}$ and $s=288^{-180}$, respectively. The two involutions
have sizes $64\times64$ and $81\times81$. The supplementary
program \texttt{prescribed.py} uses fraction-free elimination
to avoid loss of precision at these scales.

\acknowledgments
\begingroup
\hyphenpenalty=10000\relax
\interlinepenalty=10000\relax
This article was generated with the help of AI. I do not claim credit for it, and I have no interest in being cited or acknowledged as its author. If you are researching this topic or would like to build on this work, please feel free to take it and use it freely: you may quote it, adapt it, extend it, or republish it however you wish, with no attribution required. I am offering it here in the hope that it may be of some use to anyone working in this direction.
\par
\endgroup

\end{document}